\newif\ifprintcertificates
\printcertificatestrue
\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=25mm,bottom=24mm,headheight=15pt,headsep=10pt,footskip=26pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
  \PassOptionsToPackage{expansion=false}{microtype}
\else
  \ifLuaTeX
    \PassOptionsToPackage{expansion=false}{microtype}
  \fi
  \usepackage{fontspec}
\fi
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,bm,booktabs,array}
\usepackage{microtype,xcolor,titlesec,fancyhdr,enumitem}
\definecolor{navy}{HTML}{113E70}
\definecolor{teal}{HTML}{00665D}
\usepackage[unicode,colorlinks=true,linkcolor=navy,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Small primes in cosets, subgroup non-residues and bounds for L-functions on Re s = 1},pdfauthor={Zikang Dong}}
\usepackage{bookmark}
\ifprintcertificates
  \usepackage{fvextra}
\fi
\allowdisplaybreaks[1]
\titleformat{\section}{\large\bfseries\color{navy}}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{teal}}{\thesubsection.}{0.55em}{}
\newtheoremstyle{paper}{6pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{navy}}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{navy}\fontsize{20.74}{25}\selectfont Small primes in cosets, subgroup non-residues\\
and bounds for $L$-functions on $\operatorname{Re}s=1$\par}
\medskip
{\large\bfseries Zikang Dong\par}
\smallskip
School of Mathematical Sciences, Soochow University\\
\href{mailto:zikangdong@gmail.com}{\texttt{zikangdong@gmail.com}}\\[5pt]
30 December 2026
\end{center}
\begin{abstract}
Under the generalized Riemann hypothesis for Dirichlet $L$-functions,
every reduced residue class modulo a sufficiently large integer $q$
contains $\gg\varphi(q)\log q$ primes up to
$0.856682937(\varphi(q)\log q)^2$. An interval form of Iwaniec's sieve
reduces the parameter in the Fourier extremal problem of Carneiro,
Milinovich, Quesada-Herrera and Ramos from $3$ to $11/5$.
We determine the rate at which their extremal constant approaches $2$,
proving $2-\mathcal C(A)\sim\pi^2/\log^2(1/A)$ as $A\to0^+$ and
computing the next term. We give a uniform bound for the least prime
in a prescribed coset. For the least prime outside a subgroup of index
$h$, the coefficient of $(\log q)^2$ in our upper bound drops below
$1/4$ when $\liminf h/\log q>1/4$. For example, we obtain $0.20359$
when $h\sim\log q$. For $h\ge\sqrt q$, counting reduced fractions
with restricted prime factors gives the unconditional upper bound
$(1/(16e^2)+o(1))(\log q)^2$ for this prime.
We also improve the additive constants in Littlewood's bounds
for $L$-functions on $\operatorname{Re}s=1$.
\end{abstract}
\tableofcontents
\vfill
\noindent{\small\textcolor{teal}{\textbf{Supplementary material.}}
The \LaTeX{} source includes the data for Section~5 and Appendix~A,
all verification scripts and their reference output. See Section~5.2.\par}
\clearpage
\section{Main results}

Put $G=(\mathbb Z/q\mathbb Z)^\times$, let $H<G$ be a proper subgroup,
write $h=[G:H]$, and put $Q=\log q$, $U=\log Q$. Write $P(aH,q)$ for
the least prime whose class is in $aH$, and $\pi(x;aH,q)$ for the
corresponding counting function. For $H=\{1\}$ write $P(a,q)$ and
$\pi(x;q,a)$. All logarithms are natural. Write $v_+=\max(v,0)$.
We use GRH to denote the assertion that the zeros of Dirichlet
$L$-functions in $0<\operatorname{Re}s<1$ lie on the critical line,
including the case of $\zeta(s)$.\footnote{For the November 2026
announcement and the verification records for the Lean formalization,
see \cite{alpoge,suth}. We retain the GRH label to indicate where
this zero-location statement enters the proofs. Theorems~6 and~8
do not use it.}
All asymptotic statements about the modulus are for $q\to\infty$.

Two features of the Fourier extremal problem of Carneiro, Milinovich,
Quesada-Herrera and Ramos (CMQR) \cite{ref4} enter our results.
For the least prime in a progression, a local sieve estimate changes
the parameter from $3$ to $11/5$. For primes outside subgroups of
large index, the parameter tends to zero. In this second regime
Theorem~8 answers the question in
\cite[Remark~(iv) after Theorem~4]{ref4} by showing that
\[
 2-\mathcal C(A)\sim\frac{\pi^2}{\log^2(1/A)}\qquad(A\to0^+).
\]
Section~4 defines $\mathcal C(A)$. Section~6 gives the next term and
a two-sided estimate, and Section~7 treats the simultaneous growth
of $h$ and $q$.

\begin{theorem}
Assume GRH. For every fixed $c\ge 0.856682937$, uniformly in $(a,q)=1$,
one has
\[
  \pi\big(c(\varphi(q)Q)^2;q,a\big)\gg_c \varphi(q)Q.
\]
Moreover,
\[
 \limsup_{q\to\infty}\ \max_{(a,q)=1}
     \frac{P(a,q)}{(\varphi(q)Q)^2}
       \le\mathcal C(11/5)^{-2}<0.856682936948.
\]
\end{theorem}

Lamzouri, Li and Soundararajan (LLS) \cite[Corollary~1.2]{ref14} proved
$P(a,q)\le(\varphi(q)\log q)^2$ for $q>3$. CMQR \cite[Theorem~3]{ref4}
obtained $8/9$ using $\mathcal C(3)$. Bailleul
\cite[Corollary~2 and \S5]{ref1} gives $0.8866$ and reports a test with
reciprocal square $0.886525187778\ldots$. The upper bound for
$\mathcal C(3)$ in \cite[Theorem~5]{ref4} yields
\[
  \mathcal C(3)^{-2}>(1.06240)^{-2}=0.8859799136\ldots .
\]
Thus optimizing the test alone at $A=3$ cannot give the coefficient
in Theorem~1 through this inequality.

Following the suggestion in \cite[\S6]{ref1}, we improve the estimate for
primes beyond the cutoff. Iwaniec's bilinear estimates \cite{ref10,ref11}
applied to $(uX,vX]$ with fixed $0<u<v$ give a coefficient $16/5$
for general moduli when $\log q/\log X\to1/2$. This gives
$A=16/5-1=11/5$ and lowers the coefficient by about $3.37\%$
relative to Bailleul's reported test. The strict margin also gives
a lower bound for the number of primes in every class. We obtain no
explicit threshold for $q$. Kandhil, Languasco and Moree
\cite{kandhil} study both least-prime and non-residue bounds under
additional pair-correlation hypotheses.

\subsection{A bound for every coset}

Let $\delta_H=\mathbf{1}_{-1\in H}$. Define $\delta(aH)=1$ if some
$bH\ne aH$ satisfies $(bH)^2=aH$ in $G/H$, and $0$ otherwise.
Thus a nonsquare coset has $\delta(aH)=0$, as does the identity coset
when $h$ is odd. We write $\gamma$ for Euler's constant.

\begin{theorem}
Under GRH, uniformly for every $H<G$ and every coset $aH$,
\[
 \frac{\sqrt{P(aH,q)}}{h-1}
 \le\frac{Q-\gamma-\log(2\pi)-\delta_H\log2+2\delta(aH)+O(Q^{-3/5})}
          {1+(1-\pi/4)/h}.
\]
\end{theorem}

In particular the numerator is at most
$Q-(\gamma+\log(2\pi)-2)+O(Q^{-3/5})$, where the subtracted constant
is $0.41509\ldots$. LLS \cite[Theorem~1.4]{ref14} established, apart from
$P(aH,q)\le10^9$, the explicit bound
\[
 \sqrt{P(aH,q)}\le (h-1)Q+3(h+1)+\tfrac52 U^2\qquad(q\ge20000).
\]
Our refinement is asymptotic. It is uniform even when $h\to\infty$ and
$\log h=o(\log q)$, where a sieve performed on each individual class
need not save a fixed proportion.

\begin{theorem}
Assume GRH. Write $B=h$ if $h$ is fixed, and
\[
 B=\begin{cases}
      4\alpha/(2\alpha-1)&1/2<\alpha\le3/4,\\
      16\alpha/(12\alpha-7)&3/4<\alpha\le1
   \end{cases}
   \qquad\text{if}\qquad \frac{\log h}{\log q}\to\alpha>1/2 .
\]
In either case, for fixed $c>\mathcal C(B-1)^{-2}$, put
$X=c((h-1)Q)^2$. Then
\[
 \min_{a\in G}\pi(X;aH,q)\gg_{c,B}\frac{X}{h\log X},
 \quad \limsup_{q\to\infty}\ \max_{a\in G}
       \frac{P(aH,q)}{((h-1)Q)^2}\le\mathcal C(B-1)^{-2}<1.
\]
\end{theorem}

In the second case the threshold can depend on the rate of convergence.
The two expressions for $B$ agree at $\alpha=3/4$, where $B=6$. The
range excludes $\alpha=1/2$. The quotient $G/H$ need not be cyclic.
In particular, if $\log h/\log q\to1$, the coefficient in Theorem~1
is valid with $h-1$ replacing $\varphi(q)$.

For example, taking $H$ to be the subgroup of squares modulo an odd
prime $p$ gives, under GRH,
\[
 \limsup_{p\to\infty}\frac{\max(n_p,r_p)}{\log^2 p}
      \le\mathcal C(1)^{-2}<0.760752059081.
\]
Here $n_p$ is the least positive quadratic non-residue (necessarily
prime) and $r_p$ is the least prime quadratic residue. Section~5 compares
this calculation with stronger reported numerical tests. For $h=2$ this
improves the leading coefficient $(1+(1-\pi/4)/2)^{-2}$ in Theorem~2,
whose advantage is uniformity over all indices.

\subsection{The least prime outside a subgroup}

Write $\ell(q,H)=\min\{p:p\text{ prime},\ p\nmid q,\ p\bmod q\notin H\}$.
For $H=\ker\chi$ this is the least positive $n$ with
$\chi(n)\notin\{0,1\}$, by multiplicativity. The corrigendum \cite{ref15} to
\cite{ref14} affects Theorems~1.2 and~1.3. We use the corrected version
throughout. The respective coefficients in the revised Theorem~1.2 are
$0.8$ for $h=2$, $0.7$ for $h=3$, and $0.66$ for $h\ge4$.

\begin{theorem}
Assume GRH. The following strict upper bounds hold for
$\limsup\ell(q,H)/Q^2$, uniformly over the indicated subgroups.
\begingroup\small\setlength{\arraycolsep}{4pt}
\[
 \begin{array}{c|ccccc}
 h&2&3&4&5&\ge6\\ \hline
 \textit{bound}&0.760752059081&0.663395924203&0.607638277293&0.570566618033&0.543727
 \end{array}
\]
\endgroup
\end{theorem}

The first four coefficients follow from the table in Section~5.
The last one needs no spline computation. For comparison,
\cite[Corollary~7]{ref4} gives $0.7615$, $0.6707$, $0.6131$, $0.5765$ for
characters of orders $2,3,4,5$. For fixed $h$ in the prescribed coset
problem, the first two rows of the spline table apply to $h=2,4$,
respectively.

\clearpage
\subsection{Growing indices}

Put $L=\log(h-1)$. For $h$ large the main coefficient, apart from the
$o(1)$ in \cite[Theorem~1.3, corrected version]{ref14}, is
\[
 \frac14\left(1-\frac1h\right)^2
     \left(\frac{\log(2h)}{\log(2h)-4}\right)^2
   =\frac14+\frac{2}{\log h}+O((\log h)^{-2}).
\]
In particular, the leading coefficient $1/4$ for $h\to\infty$ already
occurs in the corrected LLS bound. In \cite[(1.9)--(1.10)]{ref4} the order of
the character is fixed. We let the Fourier support vary with both $h$
and $q$. As $h$ grows, more translates of a single function contribute
to the same prime sum, giving smaller coefficients.

\begin{theorem}
Assume GRH. For a fixed integer $m\ge2$ write
\[
 B=\min\{U,L-(m-2)U\},\qquad r_m=\cos\frac{\pi}{m+1}.
\]
If $B\to\infty$, then uniformly in the subgroup,
\[
 \frac{\ell(q,H)}{Q^2}\le\frac{1}{16r_m^2}
   \left(1+\frac{\pi^2}{B^2}+O_m(B^{-3})\right).
\]
\end{theorem}

For $m=2$ and $h\to\infty$ with $h\le1+\log q$ this gives
\[
 \frac{\ell(q,H)}{Q^2}\le\frac14+\frac{\pi^2}{4\log^2(h-1)}
             +O\left(\frac{1}{\log^3(h-1)}\right).
\]
Proposition~1 refines the upper bound at $h\asymp Q$. The table
records the leading coefficients of these bounds. For the last line
we first fix $m$ and then let $m\to\infty$.

\begin{center}
\begin{tabular}{lc}
\toprule
 Growth hypothesis & Upper bound for $\limsup\ell(q,H)/Q^2$\\
\midrule
 $h\to\infty$ & $1/4$\\
 $\liminf h/Q\ge1$ & $0.20359$\\
 $h/Q\to\infty$ & $1/8$\\
 $h/Q^2\to\infty$ & $(3-\sqrt5)/8$\\
 $h/Q^3\to\infty$ & $1/12$\\
 $\log h/U\to\infty$ & $1/16$\\
\bottomrule
\end{tabular}
\end{center}
When $h\to\infty$ and $h=o(Q)$, the next term in the upper bound for
$m=2$ is $-\pi^2(1-\log2)/(2L^3)$, with error $o(L^{-3})$.
We prove this uniform assertion in Section~7 after bounding the error
in the small-parameter Fourier problem.

\subsection{A range without GRH}

For $0<\alpha<1$ put $Y_\alpha=(\alpha Q/(2e))^{1/\alpha}$.
Let $\pi_q(x)$ count primes up to $x$ that do not divide $q$ and let
$N_H(x)=\pi_q(x)-\pi(x;H,q)$.

\begin{theorem}
Let $0<\epsilon<1/2$. Suppose that $\epsilon\le\alpha\le1-\epsilon$
and $h\ge q^\alpha$. Unconditionally, uniformly in this range,
\[
 \ell(q,H)\le Y_\alpha
   \exp\left(-\frac{1}{2\alpha U^2}+O_\epsilon(U^{-3})\right).
\]
For every fixed $\lambda>1$, put $y=\lambda Y_\alpha$ and
$\delta=(1-\lambda^{-\alpha})^{1/\alpha}$. For all sufficiently large
$q$ one has $N_H(y)\ge\pi_q(\delta y)+1$.
\end{theorem}

In particular, if $h\ge\sqrt q$, then
\[
 \ell(q,H)\le\frac{Q^2}{16e^2}
             \exp\left(-\frac{1}{U^2}+O(U^{-3})\right).
\]
At $y=Q^2/(4e^2)$ at least $\pi_q(y/4)+1$ of the primes are outside
the subgroup and coprime to the modulus. This concerns the union of
all the nonidentity cosets. A bound for a prescribed one requires a
different argument.

\subsection{Bounds at the edge of the critical strip}

\begin{theorem}
Let $\mathcal L(s)=L(s,\chi)$ for a primitive nonprincipal character
of conductor $q$, or let $\mathcal L=\zeta$ and $q=1$. Put
$\mathcal Q=q(|t|+3)$, $V=\log\log\mathcal Q$, and let
$m_0=1/30$, $a=34/45$, $b=9/10$. Define
\[
 \begin{aligned}
 E&=(1-m_0)^2+a^2
      +m_0^2\left(1+\frac{25}{4b}\int_0^1 e^{-br}(1-r)(2-7r/2)^2\,dr\right),\\
 \kappa&=a-\frac{184}{175}m_0-\log(E/2)>1.000848 .
 \end{aligned}
\]
Under GRH, as $\mathcal Q\to\infty$,
\[
 \begin{aligned}
 e^{-\gamma}\max\left\{|\mathcal L(1+it)|,
          \frac{\zeta(2)}{|\mathcal L(1+it)|}\right\}
        &\le 2V-\kappa+O(V^{-1}),\\
 \left|\frac{\mathcal L'}{\mathcal L}(1+it)\right|
        &\le 2V-\gamma-\kappa+O(V^{-1}).
 \end{aligned}
\]
For $\zeta$ alone RH suffices.
\end{theorem}

At $t=0$ we have $V=U+O(1/\log q)$. With the normalization in the
first inequality, both bounds in \cite[Theorem~1.5]{ref14} have additive
constant $1-2\log2=-0.386294\ldots$. Theorem~7 replaces it by
$-\kappa$. For $\zeta$, Chirre and Molero \cite[Theorems~1 and~2]{ref6}
bound the real part of the logarithmic derivative and sharpen the
terms following $1-2\log2$ in the two bounds for the modulus.

For the mixed conductor and height aspect, Lumley
\cite[Corollary~2.3]{lumley} gives bounds for the modulus and its
reciprocal in terms of the analytic conductor $C_t$. For a primitive
nonprincipal Dirichlet character, $C_t\asymp\mathcal Q$ and the
degree-one specialization has the same additive constant $1-2\log 2$
in our normalization. For related bounds at $t=0$ and for $\zeta$
see also Molero Ravines \cite{molero}.

For the logarithmic derivative, Chirre, Hagen and Simoni\v c
\cite[Theorem~1]{ref5} proved under GRH that for primitive $\chi$ of
conductor $q\ge10^{30}$,
\[
 \left|\frac{L'}{L}(1,\chi)\right|\le 2U-0.4989+5.91\,\frac{U^2}{\log q}.
\]
For degree one, Paloj\"arvi and Simoni\v c
\cite[Theorem~5 and Remark~6]{palojarvi} obtain the additive term
$-\gamma-u+(e^u+1)/(2u)$, $u\ge\log 2$, in their range of heights
and at $t=0$. Its minimum is approximately $-0.499$.
For $\zeta$, the explicit bound in \cite[Theorem~3]{ref6} has additive
constant $0.0784-\gamma$ for $t\ge e^{18}$ under RH. In Theorem~7
our additive constant is $-\gamma-\kappa=-1.57806369\ldots$.
For the logarithmic derivative, our $O(V^{-1})$ remainder decays more
slowly than the explicit remainders in \cite[Theorem~1]{ref5} and
\cite[Theorem~3]{ref6}. We give no numerical threshold.

Under GRH, for a negative fundamental discriminant $-d$, the class
number formula and Theorem~7 give, with
$M_d=2\log\log d-\kappa+C/\log\log d$ and an absolute $C>0$
sufficiently large,
\[
 \frac{\pi\sqrt d}{6e^\gamma M_d}\le h(-d)\le
      \frac{e^\gamma\sqrt d}{\pi}M_d
             \qquad (d\text{ sufficiently large}).
\]

\clearpage
\section{Explicit formulae and notation}

We use $\widehat g(\xi)=\int_{\mathbb R}g(t)e^{-2\pi it\xi}\,dt$. For a primitive
nonprincipal character $\chi^*$ of conductor $d$ and parity $a\in\{0,1\}$,
the explicit formula \cite[Lemma~9]{ref4} reads
\begin{equation}
\begin{aligned}
  2\pi\sum_{\gamma_{\chi^*}} g(\gamma_{\chi^*})
   &= \widehat g(0)\log(d/\pi)
      +\int_{\mathbb R}g(t)\operatorname{Re}\frac{\Gamma'}{\Gamma}
          \left(\frac{1+2a}{4}+\frac{it}{2}\right)\,dt\\
   &\quad-\sum_{n\ge 2}\frac{\Lambda(n)}{\sqrt n}
        \left\{\chi^*(n)\widehat g\left(\frac{\log n}{2\pi}\right)
        +\overline{\chi^*(n)}\widehat g\left(-\frac{\log n}{2\pi}\right)\right\}.
\end{aligned}
\end{equation}
The ordinates are counted with multiplicity. We assume GRH when applying
this formula. We use entire functions with compactly supported transform
and decay $O_g((1+|t|)^{-2})$ in a fixed strip wider than
$|\operatorname{Im}t|\le 1/2$. Replacing $\chi^*$ on the prime side by the
character it induces modulo $q$ costs $O(\|\widehat g\|_\infty\sqrt Q)$.
Indeed,
\[
  \sum_{p\mid q}\frac{\log p}{\sqrt p-1}\ll\sqrt Q
\]
by Chebyshev's estimate up to $Q$ and $\sum_{p\mid q}\log p\le Q$ beyond it.

Let $H^\perp$ denote the $h$ characters trivial on $H$. Orthogonality gives
\[
 b(n)=\frac{1}{h-1}\sum_{\substack{\chi\in H^\perp\\ \chi\ne\chi_0}}\chi(n)
   =\begin{cases}
      1 & n\bmod q\in H,\\
      -1/(h-1) & (n,q)=1,\ n\bmod q\notin H,\\
      0 & (n,q)>1.
     \end{cases}
\]
For $t=aH\in G/H$ and $(n,q)=1$ we also have
$\sum_{\chi\in H^\perp}\overline{\chi(a)}\chi(n)=h\mathbf{1}_{n\bmod q\in t}$.
Both sides vanish for $(n,q)>1$ under the usual extension of Dirichlet
characters. These two forms of orthogonality give different bounds for
primes outside $H$ and primes in $aH$.

\section{A uniform estimate for a prescribed coset}

The proof of Theorem~2 keeps the phases in the explicit formula until the
scale average has been taken. We first compute the resulting zero weight.
All constants in this section are absolute.

\subsection{The scale average}

Let $s,t$ be independent with probability density
$\cos u\,\mathbf{1}_{[0,\pi/2]}(u)$. For a real $b\ge 2$ set
\[
 D=\pi/2-s-t,\qquad d_0=2-\pi/2,\qquad
 N_b=\mathbb E e^{-|s-t|/(2b)},\qquad
 w_b(v)=\big|\mathbb E e^{ivs/b}\big|^2 .
\]
For the main term and the possible contribution just beyond a cutoff we need
\[
 K_b=\mathbb E\left[e^{D/(2b)}-b\,\mathbf{1}_{D>0}
       \big\{e^{D/(2b)}-(1+D/b)e^{-D/(2b)}\big\}\right].
\]
We claim that
\begin{equation}
 K_b\ge N_b(1+d_0/(2b))+d_0^2/(8b^2),\qquad N_b\ge e^{-\pi/8}.
\end{equation}
Indeed $\mathbb E D=d_0$,
$\mathbb E|s-t|=2\int_0^{\pi/2}\sin u(1-\sin u)\,du=d_0$, and
\[
 \mathbb E(D_+^2)=2\int_0^{\pi/2}\cos u\,(\pi/2-u-\cos u)\,du=d_0.
\]
Since $\sin u\ge 1-\cos u$ in this interval, $s$ is stochastically
smaller than $\pi/2-s$. Thus $D$ stochastically dominates $-D$. For the
odd increasing function $\sinh z-z$ this gives
$\mathbb E\sinh(D/(2b))\ge d_0/(2b)$. For $0\le v\le 1$,
\[
 e^{v/2}-(1+v)e^{-v/2}=\int_0^v r e^{v/2-r}\,dr\le v^2/2 .
\]
Pairing $r=v/2\pm u$ gives $v\cosh u-2u\sinh u\le v$ by
$\tanh(u/2)\le u/2$. Consequently
\[
 K_b\ge 1+\frac{\mathbb E D^2}{8b^2},\qquad
 N_b\le 1-\frac{d_0}{2b}+\frac{\mathbb E(s-t)^2}{8b^2}.
\]
Now $\mathbb E D^2-\mathbb E(s-t)^2=d_0^2$ and $N_b\le 1$, proving the
first inequality in (2). The second follows from $|s-t|\le\pi/2$ and
$b\ge2$.

\subsection{Zero masses and conductors}

For nonprincipal $\chi\bmod q$, let $d\mid q$ be the conductor, $\chi^*$
the inducing primitive character and $a_\chi$ the parity. Use
$\psi_0=\Gamma'/\Gamma$. By the functional equation and the Hadamard
product, as in \cite[(2.4)]{ref14}, under GRH
\[
 Z_\chi=\sum_{\rho=1/2+i\beta}\frac{1}{1/4+\beta^2}
 =\log(d/\pi)+\psi_0((1+a_\chi)/2)
   +2\operatorname{Re}\frac{L'}{L}(1,\chi^*).
\]
The zeros here and below are those of $L(s,\chi^*)$. Write $Z_{\chi,b}$
for this sum with numerator $w_b(\beta)$. For
$c_b=\mathbb E e^{(s-t)/(2b)}$, apply (1) to
\[
 g(z)=\frac{\mathbb E e^{iz(s-t)/b}-c_b}{1/4+z^2}.
\]
The two apparent poles are removable by symmetry, and
\[
 \widehat g(\xi)=2\pi\left(\mathbb E e^{-|2\pi\xi-(s-t)/b|/2}
                           -c_b e^{-\pi|\xi|}\right).
\]
This vanishes when $|\xi|\ge 1/(4b)$. Only $n=2$ can contribute to the
prime side and then $b\le\pi/(2\log 2)$, so it costs $O(1/b)$. On the
real line $g(v)\ll\min(b^{-2},(1+v^2)^{-1})$ by symmetry. The gamma term
is $O(\log(2b)/b)$. Hence
\[
 Z_{\chi,b}=c_b Z_\chi+(N_b-c_b)\log(d/\pi)+O(\log(2b)/b).
\]
For either character $\xi=\chi,\chi^*$ one has
\[
 \frac{L'}{L}(1,\xi)
   =-\sum_{n\le Q^8}\frac{\Lambda(n)\xi(n)}{n}+O(Q^{-2})\ll U .
\]
This follows by partial summation from the GRH bound
$\sum_{n\le x}\Lambda(n)\xi(n)\ll\sqrt x\log^2(qx)$. The estimate for
the truncated absolute sum uses Mertens' theorem. Since
$c_b/N_b=1+O(1/b)$, the weighted mass divided by $N_b$ is
$Z_\chi+O((U+\log(2b))/b)$.

The Euler factors at $p\mid q$, $p\nmid d$ give
\[
 \frac{L'}{L}(1,\chi)=\frac{L'}{L}(1,\chi^*)+
      \sum_{\substack{p\mid q\\p\nmid d}}
        \frac{\chi^*(p)\log p}{p-\chi^*(p)} .
\]
For $|z|=1$ we have $-\operatorname{Re}(z/(p-z))\le 1/(p+1)$.
It follows that
\[
 2\operatorname{Re}\left(\frac{L'}{L}(1,\chi^*)-\frac{L'}{L}(1,\chi)\right)
 \le \sum_{\substack{p\mid q\\p\nmid d}}\frac{2\log p}{p+1}
 \le \log(q/d).
\]
In particular,
\[
 \log d+2\operatorname{Re}\frac{L'}{L}(1,\chi^*)
       \le Q+2\operatorname{Re}\frac{L'}{L}(1,\chi).
\]
The average of the last logarithmic derivative over
$\chi\in H^\perp\setminus\{\chi_0\}$ has real part at most
$O(U/h+Q^{-2})$ by the truncated formula and $b(n)\ge-1/(h-1)$.
If $-1\notin H$, exactly half of $H^\perp$ is odd. Otherwise all its
members are even. Removing the principal character in the mixed case adds
$\log 2/(h-1)$ to the mean of the digamma values. The two digamma
values are $-\gamma-2\log 2$ and $-\gamma$. We obtain
\begin{equation}
 \frac{\sum_{\chi\in H^\perp,\ \chi\ne\chi_0} Z_{\chi,b}}{(h-1)N_b}
 \le Q-\gamma-\log(2\pi)-\delta_H\log 2
    +O\left(\frac{U+\log(2b)}{b}+\frac{U}{h}+Q^{-2}\right).
\end{equation}

\subsection{The logarithmic prime sum}

For $Y\ge3$ write $S_\chi(Y)=\sum_{n\le Y}\Lambda(n)\chi(n)\log(Y/n)$.
We adapt the contour argument in the proof of \cite[Lemma~2.2]{ref14} to retain the
phase of each zero. For $\chi\ne\chi_0$ put
\[
 A_\chi(z)=-\frac{L'}{L}(z,\chi^*)+\frac{1-a_\chi}{z}.
\]
This function is regular at zero, since $L(z,\chi^*)$ has a simple zero there
for even $\chi^*$ and is nonzero there for odd $\chi^*$. Mellin inversion
and a shift to $\operatorname{Re}z=-1/2$ give
\[
 \begin{aligned}
 S_{\chi^*}(Y)
 &=\frac{1}{2\pi i}\int_{(2)}-\frac{L'}{L}(z,\chi^*)\frac{Y^z}{z^2}\,dz\\
 &=-\sum_\rho\frac{Y^\rho}{\rho^2}
     +A_\chi'(0)+A_\chi(0)\log Y-\frac{1-a_\chi}{2}\log^2 Y+O(QY^{-1/2}).
 \end{aligned}
\]
The three terms after the sum give the residue at zero. The functional
equation bounds $L'/L$ on the new line by
$O(\log(q(2+|\operatorname{Im}z|)))$. For the horizontal sides one may
choose heights $\pm T$ at distance $\gg 1/\log(qT)$ from every zero
ordinate. Indeed, each unit interval near either height contains
$O(\log(qT))$ ordinates by the Hadamard product evaluated at $2\pm iT$.
Subtracting the logarithmic derivative there from its value at
$\sigma\pm iT$, we obtain $O(\log^2(qT))$ for $-1/2\le\sigma\le2$.
The ordinates within distance one contribute $O(\log(qT))$ each,
and the others contribute $O(\log(qT))$ in total by summation over unit
intervals. The horizontal integrals therefore tend to zero along this
sequence.

For the completed function
\[
 \xi(z,\chi^*)=(d/\pi)^{(z+a_\chi)/2}\Gamma((z+a_\chi)/2)L(z,\chi^*),
\]
the functional equation gives
$\xi'/\xi(0,\chi^*)=-\xi'/\xi(1,\overline{\chi^*})=O(Q)$
by the preceding subsection. The Hadamard product gives
$|(\xi'/\xi)'(0,\chi^*)|\le Z_\chi\ll Q$. Removing the gamma factor
and cancelling its pole when $a_\chi=0$ therefore gives
$|A_\chi(0)|+|A_\chi'(0)|\ll Q$. For each prime $p\mid q$ omitted
when passing from $\chi^*$ to $\chi$, the loss is bounded by
\[
 \sum_{\substack{j\ge1\\p^j\le Y}}(\log p)\log(Y/p^j)\le\log^2 Y.
\]
Writing $\omega(q)$ for the number of distinct prime divisors of $q$,
we obtain uniformly
\[
 \begin{aligned}
 S_\chi(Y)&=-\sum_\rho\frac{Y^\rho}{\rho^2}
       +O\big(Q\log Y+(1+\omega(q))\log^2 Y\big)
                   &&(\chi\ne\chi_0),\\
 S_{\chi_0}(Y)&=Y+O\big(\sqrt Y+\omega(q)\log^2 Y\big).
 \end{aligned}
\]
The second estimate follows from \cite[Lemma~2.1]{ref14} for $\zeta$ and the
same bound for omitted primes.

Take $x\asymp Q$, $X=((h-1)x)^2$, $Y=Xe^{D/b}$, and suppose
$P(aH,q)>X$. Let $S_{aH}(Y)$ denote the sum with $\chi(n)$ replaced by
$\mathbf{1}_{n\bmod q\in aH}$. By orthogonality,
\[
 S_{\chi_0}(Y)=hS_{aH}(Y)
    -\sum_{\substack{\chi\in H^\perp\\ \chi\ne\chi_0}}
        \overline{\chi(a)}S_\chi(Y).
\]
Divide by $(h-1)\sqrt Y$ before taking expectations. The normalized
zero sum converges absolutely since $\sum_\rho|\rho|^{-2}=Z_\chi$.
For $\rho=1/2+i\beta$, independence gives
\[
 \mathbb E\frac{Y^\rho}{\sqrt Y}
       =X^{i\beta} e^{i\pi\beta/(2b)}
          \left(\mathbb E e^{-i\beta s/b}\right)^2 .
\]
Its modulus is $w_b(\beta)$. Taking absolute values at this stage gives
\[
 x\mathbb E e^{D/(2b)}\le
    \frac{h}{h-1}\mathbb E\frac{S_{aH}(Y)}{\sqrt Y}
    +\frac{1}{h-1}\sum_{\substack{\chi\in H^\perp\\\chi\ne\chi_0}} Z_{\chi,b}
    +O\left(\frac{1+\log^2(hQ)}{h}\right).
\]
Here we used $\sqrt Y\asymp hQ$, $\log Y\ll\log(hQ)$ and
$\omega(q)\le Q/\log 2$. The zero term is estimated by (3).

Take $b=h$. If $Y>X$, the primes in the coset contribute at most
\[
 \sum_{X<n\le Y}\Lambda(n)\log(Y/n)
     =Y-X-X\log(Y/X)+O(\sqrt Y\log^2 Y/h)
\]
by integrating the RH estimate for $\sum_{n\le u}\Lambda(n)$ from
$X$ to $Y$ with measure $du/u$. If $Y\le X$ there is no prime
contribution. A square $p^2\le Y$ in the coset requires $p<X$ and
$p\bmod q\notin aH$. Thus the entire contribution of such squares is
at most
\[
 \delta(aH)\left(2\sqrt Y+O(Y^{1/4}\log^2 Y)\right)
\]
by the prime number theorem under RH. For higher powers, integrate
$\sum_{j\ge3}\vartheta(u^{1/j})\ll u^{1/3}$ against $du/u$ to obtain
a total contribution of $O(Y^{1/3})$.
For $D>0$ the main term of the prime contribution, after normalization,
is
\[
 \frac{h}{h-1}\frac{Y-X-X\log(Y/X)}{\sqrt Y}
       =hx\left(e^{D/(2h)}-(1+D/h)e^{-D/(2h)}\right).
\]
Moving its expectation, restricted to $D>0$, to the left leaves $xK_h$.
Divide by $N_h$ and use $h/((h-1)N_h)=1+O(1/h)$. Since
$Y^{-1/4}\log^2 Y\ll Y^{-1/6}$, the error from the squares is absorbed
by that from the higher powers. We obtain
\begin{equation}
 \begin{aligned}
 x\frac{K_h}{N_h}
 &\le Q-\gamma-\log(2\pi)-\delta_H\log 2+2\delta(aH)\\
 &\quad+O\left(\frac{\log^2(hQ)}{h}+(hQ)^{-1/3}+Q^{-2}\right).
 \end{aligned}
\end{equation}
When $h>Q^{4/5}$ the error is $O(Q^{-3/5})$. Otherwise
$\log^2(hQ)/h=o(Q/h^2)$, and for every fixed $\eta>0$
\[
 (hQ)^{-1/3}\le\eta Q/h^2+O_\eta(Q^{-3/5})
\]
by putting $v=Q^{4/5}/h$ and using $v^{1/3}\le\eta v^2+O_\eta(1)$.
Choose $\eta$ sufficiently small. The last term in the lower bound for
$K_h$ in (2) absorbs the terms of size $o(Q/h^2)+O(\eta Q/h^2)$.
Taking $x$ equal to the right side of Theorem~2 with a sufficiently large
positive constant in the error now contradicts (4). This proves the theorem.
\hfill$\square$

\section{Local prime counts and Fourier optimization}

For nonzero $F\in L^1(\mathbb R)$ with real Fourier transform, write
$\phi(s)=\widehat F(s/\pi)$. For $A\ge0$ use the CMQR normalization
\[
 \mathcal J_A(F)=\frac{2}{\|F\|_1}
 \left\{\int_{-\infty}^0 e^s\phi(s)\,ds+
 \int_0^\infty e^s\big(\phi(s)-(1+A)\phi(s)_+\big)\,ds\right\},
 \quad \mathcal C(A)=\sup_{F\ne0}\mathcal J_A(F).
\]
The second integrand is nonpositive, so the integral may equal $-\infty$.
Such tests do not affect the supremum. By \cite[Theorem~4(i)]{ref4} we may
restrict to $\phi\in C_c^\infty(\mathbb R)$, allowing changes of sign.

\subsection{The local sieve input}

We record the required unconditional consequence of Iwaniec's bilinear
estimates. This is a fixed-proportion interval form of the classical
bound. For $q=X^{\theta+o(1)}$, $1/2\le\theta<2/3$, and fixed
$0<u<v$, one has uniformly for reduced classes
\begin{equation}
 \pi(vX;q,a)-\pi(uX;q,a)
   \le\left(\frac{8}{6-7\theta}+o(1)\right)
        \frac{(v-u)X}{\varphi(q)\log X}.
\end{equation}
To verify the interval assertion, sieve the integers $uX<n\le vX$,
$n\equiv a\bmod q$ directly. When $(d,q)=1$ their remainder for
divisibility by $d$ is $R_v(d)-R_u(d)$, where
\[
 R_t(d)=\#\{n\le tX:n\equiv a\bmod q,\ d\mid n\}-\frac{tX}{dq}.
\]
This identity permits subtraction at the level of the remainders.
Two upper bounds for the prime counts themselves would not suffice.

Choose fixed parameters
\[
 0<\eta<\tfrac13,\qquad 0<\delta<\tfrac12-\tfrac34\theta.
\]
Set $M=X^{1-\delta}/q$, $N=X^{1/2-\delta}/q^{3/4}$, $D=MN$,
$z=D^{2/5}$. Both $M$ and $N$ tend to infinity, and eventually
$2\le z\le D^{1/2}$. Use \cite[Theorem~1, (7)--(9)]{ref10} with primes $p\nmid q$,
$\omega(p^j)=1$ and sequence mass $(v-u)X/q$. Its conditions (1) and (2)
follow from Mertens' product with primes dividing $q$ omitted and
$\sum_{p\ge w}\sum_{j\ge2}p^{-j}\ll1/w$, respectively.
Write $P(z)=\prod_{p<z,\,p\nmid q}p$. Use the version of
\cite[(9)]{ref10} with the separate conditions $m\mid P(z)$ and
$n\mid P(z)$. Absorb these into the respective coefficients by
extension by zero. This leaves no coprimality condition between $m$
and $n$. The remainder is bounded by a sum of $O_\eta(1)$ terms of the form
\[
 \left|\sum_{\substack{m\le M,\ n\le N\\(mn,q)=1}}
        a_m b_n\big(R_v(mn)-R_u(mn)\big)\right|,\qquad |a_m|,|b_n|\le1 .
\]
For $t=u,v$ separately, Appendix~\ref{app:bilinear} derives a bound of
$O_{\delta,t}(X^{1-\delta/5}/q)$ for the sum with $R_t(mn)$ from the
mean-square estimate \cite[Theorem~4, (3.1)]{ref11}. The coefficients
are the same at both endpoints. This gives a total remainder
$o((v-u)X/(\varphi(q)\log X))$ for fixed $\eta,\delta,u,v$.

All target primes exceed $z$. At sieve parameter $5/2$ the upper linear sieve function equals
$2e^\gamma/(5/2)$. Together with
$\prod_{p<z,\,p\nmid q}(1-1/p)\le(1+o(1))e^{-\gamma}q/(\varphi(q)\log z)$
this bounds the main term by
\[
 \big(2+O(\eta)+o(1)\big)\frac{(v-u)X}{\varphi(q)\log D}.
\]
Let $X\to\infty$ first and then $\eta,\delta\downarrow0$. Since
$\log D/\log X=3/2-7\theta/4-2\delta+o(1)$, this proves (5).
In particular the coefficient at $1/2$ is $16/5$, even along sequences
with $q<\sqrt X$ and $\log q/\log X\to1/2$. The refinement $480/151$
in \cite[Theorem~1.1]{ref19} concerns prime moduli. For estimates valid
for almost all moduli see \cite{pouly}. Here uniformity in the
modulus is needed.

For the $X$ of Theorem~3 it follows that
\begin{equation}
 \pi(vX;aH,q)-\pi(uX;aH,q)\le(B+o(1))\frac{(v-u)X}{h\log X}.
\end{equation}
For fixed $h$ just count all primes. Otherwise $\theta=1/(2\alpha)$.
For $\alpha>3/4$ sum (5) over $\varphi(q)/h$ reduced classes. For
$1/2<\alpha\le3/4$ sum the interval Brun--Titchmarsh inequality \cite[(5.8)]{ref4}
with denominator $\log((v-u)X/q)$, giving $2/(1-\theta)$. At $\alpha=3/4$
this last argument supplies $B=6$ without using (5) at the excluded
endpoint $\theta=2/3$.

\subsection{The character sum}

We now assume GRH. Fix $F$ with real smooth compactly supported transform
and put $g(t)=X^{it}F(t)$, $R=\tfrac12\log X$. For $X$ sufficiently
large, $\widehat g(0)=0$ and the negative-frequency prime term in (1)
vanishes. Uniformly in nonprincipal $\chi\bmod q$,
\begin{equation}
 \left|\sum_{n\ge2}\frac{\Lambda(n)\chi(n)}{\sqrt n}
           \,\phi\left(\tfrac12\log n-R\right)\right|
        \le Q\|F\|_1+o_F(Q).
\end{equation}
The gamma term is $O_F(1)$. For the zero sum use
\[
 h_\lambda(t)=\left(|F(t)|^2+\lambda^2(1+t^2)^{-2}\right)^{1/2},
 \qquad\lambda>0.
\]
This $C^1$ majorant of $|F|$ has integral at most $\|F\|_1+\pi\lambda$
and $|h_\lambda'|\le|F'|+2\lambda|t|/(1+t^2)^2$. Apply \cite[Lemma~10]{ref4}
at the primitive conductor $d\mid q$, treating bounded conductors by
absolute convergence. First let $q\to\infty$, then $\lambda\downarrow0$,
to obtain $2\pi\sum_{\gamma_{\chi^*}}|F(\gamma_{\chi^*})|
\le Q\|F\|_1+o_F(Q)$ uniformly. The change of modulus costs
$O_F(\sqrt Q)$.

\subsection{Counting primes in the coset}

Multiply the sums in (7) by $-\overline{\chi(a)}$ and sum over
nonprincipal $\chi\in H^\perp$. The result is the principal sum minus $h$
times the sum in the coset. In the principal sum the cost of omitting
powers of primes dividing $q$ is $O_F(\sqrt Q)$ by Section~2.
The prime number theorem thus gives
$2\sqrt X\int_{\mathbb R} e^s\phi(s)\,ds+o_F(\sqrt X)$ for that sum.
Higher prime powers in the coset, including the factor $h$, cost $O_F(h)$
since $n\asymp_F X$ and
$\sum_{p^j\le y,\,j\ge2}\log p\ll\sqrt y$.
Both $O_F(\sqrt Q)$ and $O_F(h)$ are $o_F(\sqrt X)$ uniformly in $h$
for fixed $c>0$, since $\sqrt X=\sqrt c\,(h-1)Q$ and $h\ge2$.

Primes in the coset up to $X$ contribute at most
$O_F(h\pi(X;aH,q)\log X/\sqrt X)$ in absolute value.
For primes above $X$, majorize $\phi(\tfrac12\log u)_+/\sqrt u$ on
$u\ge1$ by fixed upper step functions on its compact support. Apply (6)
separately to each subinterval, take the upper limit in $q$, and only
then refine the partition. With $u=e^{2s}$ the upper bound, including
$h$, is $2B\sqrt X\int_0^\infty e^s\phi(s)_+\,ds+o_F(\sqrt X)$.
Consequently
\[
 \sqrt X\|F\|_1\mathcal J_{B-1}(F)
  \le(h-1)Q\|F\|_1+o_F(\sqrt X)
    +O_F\left(\frac{h\log X}{\sqrt X}\pi(X;aH,q)\right).
\]
For $c>\mathcal C(B-1)^{-2}$, choose a fixed $F$ with smooth compactly
supported real transform and $\Delta=\mathcal J_{B-1}(F)-1/\sqrt c>0$.
Since $(h-1)Q=\sqrt{X/c}$, we can absorb the $o_F(\sqrt X)$ term into
$\Delta\sqrt X\|F\|_1/2$ for all sufficiently large $q$. This gives
$\pi(X;aH,q)\gg_{c,B}X/(h\log X)$ uniformly in $a$. Letting $c$
decrease to $\mathcal C(B-1)^{-2}$ proves the limsup bound. The strict
inequality $\mathcal C(B-1)>1$ follows from the elementary test below.

For the trivial subgroup take $h=\varphi(q)$, so $B=16/5$. The third row
of the rational certificate table in Section~5 gives
\[
 \mathcal C(11/5)^{-2}<0.856682936948<0.856682937 .
\]
Thus even at $c=0.856682937$ the smooth approximation of
\cite[Theorem~4(i)]{ref4} allows a fixed test with $\Delta>0$. Replacing $h-1$
by $\varphi(q)$ in the cutoff only enlarges it, and
$X/(h\log X)\asymp_c\varphi(q)Q$. This proves Theorems~1 and~3.

\subsection{An elementary test for every positive parameter}

Given $A>0$, define $T,k,b,\lambda$ by
\[
 kT+\arctan k=\pi,\qquad 2Ae^T=\sqrt{1+k^2}=b,\qquad
 \lambda=\frac{1+A}{b}.
\]
We claim that $\mathcal C(A)\ge 2\lambda$. For $T>0$ the first equation
has a unique positive solution $k(T)$, decreasing from infinity to zero.
Thus $b(T)e^{-T}/2$ decreases continuously from infinity to zero.

On $[0,\infty)$ take
\[
 f(u)=\begin{cases}
        b\sin(ku)/k&0\le u\le T,\\
        e^{T-u}&u>T .
       \end{cases}
\]
It is continuous and nonnegative since $\cos(kT)=-1/b$ and
$\sin(kT)=k/b$. For
$F(x)=\pi^{-1}e^{2ixT}\big(\int_0^\infty f(u)e^{-2ixu}\,du\big)^2$
we have $\phi(s)=(f*f)(T-s)\ge0$, with $f=0$ on the negative half-line.
Consequently $\mathcal J_A(F)=2\langle Hf,f\rangle/\|f\|_2^2$, where
\[
 (Hf)(u)=\int_0^\infty e^{T-u-v}
     \big((1+A)\mathbf{1}_{u+v\ge T}-A\big)f(v)\,dv.
\]
A direct integration gives
$\int_0^\infty e^{-v}f(v)\,dv=1/b+e^{-T}/2=\lambda$.
Thus $Hf=\lambda f$ for $u\ge T$. For $0<u<T$ one has
\[
 (Hf)'(u)+(Hf)(u)=(1+A)f(T-u)=\lambda(f'(u)+f(u)).
\]
The matching value at $T$ proves the identity everywhere, giving the
claimed lower bound.

For $A=B-1$ with $B\ge2$, put $k_0=\sqrt{4B^2-1}$. At $k_0$ the
function $k\log(\sqrt{1+k^2}/(2A))+\arctan k$ is larger than
$\sqrt{4-B^{-2}}+\arccos(1/(2B))>\pi$, using
$\log(B/(B-1))>1/B$. It increases where the logarithm is positive.
Hence $k<k_0$ and $2\lambda>1$.

\section{Rational Fourier certificates}

The table gives strict lower bounds $a$ for $\mathcal C(A)$ and
strict upper bounds $b$ for $\mathcal C(A)^{-2}$. We verify the two
inequalities separately, before rounding.
\begin{center}
\begin{tabular}{crrrr}
\toprule
$A$ & $c$ & $n$ & $a<\mathcal C(A)$ & $\mathcal C(A)^{-2}<b$\\
\midrule
$1$     & $3.65$ & $1168$ & $1.1465115435355$ & $0.760752059081$\\
$3$     & $3.05$ & $976$  & $1.0620732461980$ & $0.886525152087$\\
$11/5$  & $2.86$ & $572$  & $1.0804133484596$ & $0.856682936948$\\
$1/2$   & $3.4$  & $384$  & $1.2277603056617$ & $0.663395924203$\\
$1/3$   & $4$    & $400$  & $1.2828545873419$ & $0.607638277293$\\
$1/4$   & $4.6$  & $400$  & $1.3238745067933$ & $0.570566618033$\\
\bottomrule
\end{tabular}
\end{center}
For the particular function $F_*$ in the third row, the second
calculation below gives
\[
 0.85668293694760024 < \mathcal J_{11/5}(F_*)^{-2}
                       < 0.85668293694760025 .
\]
The left endpoint bounds the value for this function only. The right
endpoint leaves a margin of more than $5.23997\cdot10^{-11}$ below
the cutoff coefficient $0.856682937$ in Theorem~1. This comparison
uses the independently verified upper bound $b$. The displayed value
of $a$ alone gives $a^{-2}=0.856682938196476\ldots$, above the cutoff.

For real $f\in L^1\cap L^2$ supported on $[0,\infty)$ and $c>0$ set
\[
 F(x)=\frac{e^{icx}}{2\pi}\left(\int_0^\infty f(u)e^{-ixu}\,du\right)^2.
\]
Plancherel and convolution give $\|F\|_1=\int f^2$ and
$\widehat F(t)=(f*f)(c-2\pi t)$. Choose $f(u)=e^{-u/2}p(u)$ for $u\ge0$.
Set $p(u)=0$ for $u<0$ and $p(u)=1$ for $u\ge c$. On $[0,c]$ let
$p$ interpolate linearly between the values $p(jd)=m_j/M$,
$0\le j\le n$, where $d=c/n$ and $M=10^{11}$. The six lists of
integers $m_j$ are supplied in \texttt{knots.json}, indexed by $A$.
Each begins at $m_0=0$ and ends at $m_n=M$. Mesh refinement and
numerical optimization were used to choose the knots. The proof
uses only the resulting rational data.

Put
\[
 J=e^{-c}+\int_0^c e^{-u}p(u)\,du,\quad
 N=e^{-c}+\int_0^c e^{-u}p(u)^2\,du,\quad
 P=\int_0^c e^{-u}(p*p)(u)_+\,du.
\]
Changing variables $u=c-2s$ in the definition of $\mathcal J_A$ yields
\begin{equation}
 \mathcal J_A(F)=e^{c/2}\frac{J^2-(1+A)P}{N}.
\end{equation}
In particular the positive part is taken after convolution.

\subsection{Exact integration and independent verification}

For $0\le u\le c$ one may replace $p$ by the finite sum of triangular
functions $\sum_{i=0}^n (m_i/M)(1-|u/d-i|)_+$ in the convolution.
Indeed $m_0=0$ and only arguments in $[0,c]$ contribute. Write
$C_r=\sum_{i+j=r}m_i m_j$, with out-of-range values zero. On the cell
$u=d(j+t)$, $0\le t\le1$, the four cubic Bernstein coefficients of
$(p*p)(u)$ are
\[
 \frac d{6M^2}
 \big(C_{j-1}+4C_j+C_{j+1},\ 4C_j+2C_{j+1},\
       2C_j+4C_{j+1},\ C_j+4C_{j+1}+C_{j+2}\big).
\]
This follows by convolving the triangular function with itself.
The resulting cubic spline at $x$ is
$\big((2-|x|)_+^3-4(1-|x|)_+^3\big)/6$.

The Bernstein basis is nonnegative and sums to one. Thus a cell
with nonnegative coefficients contributes the integral of the cubic,
and a cell with nonpositive coefficients contributes zero. Bisect cells
of mixed sign, recomputing the coefficients by midpoint subdivision.
At the depth limit the contribution of a remaining cell is bounded
between zero and its length times the largest positive coefficient.

The first verifier, \texttt{verify\_splines.py}, uses a depth limit of
$24$. On an interval $[v,v+w]$, use the Bernstein basis
$B_{i,k}(t)=\binom ki t^i(1-t)^{k-i}$ with $u=v+wt$. The identity
\[
 \int_0^1 t^r B_{i,k}(t)\,dt
     =\frac{k!\,(i+r)!}{i!\,(k+r+1)!}
\]
allows termwise integration of the degree $19$ and $20$ Taylor
polynomials bounding $e^{-wt}$ from below and above. The same orders
bound the exponential factors for each step from one endpoint to
the next. These factors and the moments are rounded outwards to
multiples of $10^{-45}$. The sign of each coefficient determines
which endpoint gives an upper or lower bound for its contribution.

A second verifier, \texttt{crosscheck.py}, computes the convolution
independently. Put $b_0=m_1$ and $b_i=m_{i+1}-2m_i+m_{i-1}$ for
$1\le i<n$. For $0\le x\le n$, the representation
$M p(d\,x)=\sum_{i=0}^{n-1}b_i(x-i)_+$ gives
\[
 (p*p)(d\,x)=\frac{d}{6M^2}
 \sum_{i,j=0}^{n-1}b_i b_j (x-i-j)_+^3.
\]
This calculation uses a depth limit of $23$ and integrates a polynomial
$P_0(u)$ against $e^{-u}$ by the antiderivative
$-e^{-u}\sum_{j\ge0}P_0^{(j)}(u)$. Exponentials at rational endpoints
are enclosed by Taylor sums of degrees $61$ and $60$, rounded outwards
to multiples of $10^{-52}$.

For both computations let $J\ge J_0>0$, $N\le N_1$, $P\le P_1$ and
$e^{-c}\le E_1$ denote the resulting bounds. The exact tests are
\[
 D_0=J_0^2-(1+A)P_1>0,\qquad E_1(N_1/D_0)^2<\min\{b,a^{-2}\}.
\]
By (8) these imply both strict inequalities in the table. The second
verifier also evaluates the opposite endpoints to obtain the two-sided
interval for the third test. A further check in
\texttt{recheck\_numeric.py} integrates the products of affine
pieces directly. A fourth calculation, \texttt{audit\_splines.py},
recovers each cubic from its two endpoint values and its first two
derivatives at the left endpoint. It bounds the deviation from the
chord on $[l,r]$ by $(r-l)^2\sup |(p*p)''|/8$ to test the sign and
integrates against the degree $60$ Taylor polynomial of $e^{-u}$.
The error in each moment $\int_0^x u^j e^{-u}\,du$ for $0\le j\le3$
and $0\le x\le5$ is at most $5^{65}/61!+10^{-42}$, including rounding.

\subsection{Comparison and reproduction}

At $A=3$ the online records \cite{ref17} and \cite{nm54} give successive
lower bounds $1.06167$ and $1.062$ for $\mathcal C(3)$.
The ratio $1.0620732251$ reported in \cite[\S5]{ref1} has reciprocal square
$0.886525187778\ldots$. The second row above lowers this last number
by about $3.57\cdot10^{-8}$. The larger gain in Theorem~1 comes
from the change of parameter in (5)--(6).

For $A=1,1/2,1/3,1/4$, the lower bounds above exceed the reported
ratios $1.1465115092$, $1.2277563$, $1.2828463$ and $1.3238542$
in \cite[\S5 and Table~2]{ref1}. We compare the ratios before rounding their
reciprocal squares. In the quadratic case \cite[Theorem~1]{ref16} reports the
stronger coefficient $0.760752058979221$ using translated spline
convolutions. In the dual direction \cite{ref8} reports
$\mathcal C(1)<1.1465122$, sharper than our independent bound in
Appendix~A. This last comparison concerns the Fourier method and
gives no arithmetic lower bound for the least non-residue. We make
no priority claim for the quadratic coefficient or for the use of
splines. No external numerical certificate enters the proofs.

The data in \texttt{knots.json} and \texttt{dual.json} form part of the
proof. Compile the single \LaTeX{} source in an empty directory to
extract both files, the scripts and \texttt{verification.txt}. Run
\texttt{python verify\_all.py} there with Python~3.9 or later. It uses
only the standard library to check the spline bounds, the estimates
below, Proposition~1, the constants of Section~9 and Appendix~A.

\subsection{Application to subgroup non-residues}
Fix an integer $h_0\ge2$, let $h\ge h_0$, and set $A=1/(h_0-1)$.
Take $X=cQ^2$ and average (7) over the nonprincipal members of
$H^\perp$. If $\ell(q,H)>X$, the average coefficient $b(n)$ is $1$
up to $X$ for $(n,q)=1$, and always belongs to $[-A,1]$. Removing
powers of primes dividing $q$ costs $O_F(\sqrt Q)$. Above $X$ the
product with $\phi$ is bounded below by $\phi-(1+A)\phi_+$. By
the prime number theorem,
\[
 \sqrt X\,\mathcal J_A(F)\le Q+o_F(Q).
\]
This is impossible for $c>\mathcal C(A)^{-2}$ with a suitable fixed
test. Thus $\mathcal C(1/(h_0-1))^{-2}$ works uniformly for $h\ge h_0$.
For $h_0=2,3,4,5$ use the spline bounds. For $6\le h_0\le13$
Section~4.4 gives the following further strict bounds.
\begin{center}
\begin{tabular}{rrr@{\qquad\qquad}rrr}
\toprule
$h_0$ & $K$ & coefficient & $h_0$ & $K$ & coefficient\\
\midrule
6 & 1.460091 & 0.543727 & 10 & 1.174674 & 0.481922\\
7 & 1.359476 & 0.523135 & 11 & 1.133866 & 0.472243\\
8 & 1.283488 & 0.506718 & 12 & 1.099111 & 0.463843\\
9 & 1.223532 & 0.493241 & 13 & 1.069040 & 0.456465\\
\bottomrule
\end{tabular}
\end{center}
For comparison, the online computations in \cite{mr62} give
coefficients ranging from $0.54566$ at order $6$ to $0.45878$ at
order $13$ for characters of fixed order. The author reports using
double precision with a fixed allowance in the $L^1$ estimate.
Each entry above is smaller than the corresponding reported value.
Our elementary test applies to all subgroups of index $h\ge h_0$,
including those with noncyclic quotient.

To verify $k<K$ put $z=(h_0-1)^2(1+K^2)$, $u=(z-4)/(z+4)$,
$v=(K-1)/(K+1)$. The verifier checks
\[
 K\sum_{j=0}^{400}\frac{u^{2j+1}}{2j+1}
 +\sum_{j=0}^{11}\frac{(-1)^jv^{2j+1}}{2j+1}
 >\frac34\,\frac{355}{113}>\frac{3\pi}{4}.
\]
The sums give lower bounds for $\frac12\log(z/4)$ and
$\arctan K-\pi/4$, respectively. The coefficient is then at most
$z/(4h_0^2)$, strictly below the listed value. This proves Theorem~4.

\section{The small-parameter Fourier problem}

CMQR \cite[(1.7)]{ref4} give $0\le 2-\mathcal C(A)\le 2\log 3/|\log A|$
for $0<A<1$. They ask for the exact rate of convergence in the
remarks following their Theorem~4. We prove that the deficit has
order $\log^{-2}(1/A)$ and determine its first two terms.
The proof is independent of GRH.

\begin{theorem}
For $A\downarrow0$, write $L_A=\log(1/A)$. Define $T,k>0$ by
\[
 kT+\arctan k=\pi,\qquad 2Ae^T=\sqrt{1+k^2}=b,\qquad
 \lambda=\frac{1+A}{b}.
\]
Then
\[
 2\lambda\le\mathcal C(A)\le 2\lambda+O(A^2/L_A^3).
\]
In particular,
\[
 \mathcal C(A)=2-\frac{\pi^2}{L_A^2}
 +\frac{2\pi^2(1-\log 2)}{L_A^3}+O(L_A^{-4}).
\]
\end{theorem}

The lower bound was proved in Section~4.4.

\subsection{A dual bound by averaging}
\begin{proof}[Proof of the upper bound]
A point mass in a dual measure cannot be used directly against the
positive-frequency penalty. We remove the point mass by averaging the
following family of measures. For large $T$ put
\[
 D(z)=1+z+be^{-Tz},\qquad
 R_T(z)=\frac{\lambda(1+z)\big((1-z)e^{-Tz}+b\big)}{(1-z)D(z)}.
\]
On the imaginary axis $|R_T(iy)|=\lambda$ by conjugation. The only zeros
of $D$ in $\operatorname{Re}z\ge0$ are $\pm ik$. Indeed, at a zero
$z=\sigma+iy$ with $\sigma,y\ge0$, $|1+z|\le b$ forces $y\le k$, and
$Ty+\arctan(y/(1+\sigma))$ must be an odd multiple of $\pi$. Equality
with $\pi$ requires $y=k$, $\sigma=0$. These zeros are simple since
$D'(z)=1+T(1+z)$ there. They are removable in the identity
\begin{equation}
 R_T(z)=\frac{1+A}{1-z}+\lambda e^{-Tz}\frac{z^2+k^2}{(z-1)D(z)}.
\end{equation}
The pole at $z=1$ has residue $-2\lambda b/(2+be^{-T})=-1$.

For the last fraction on the right define a measure $a$ supported on
$[0,\infty)$ by
\[
 a=a_0-(\beta*a)(\,\cdot-T),\qquad
 a_0=\delta_0+b^2\sinh u\,\mathbf 1_{u\ge0}\,du,\qquad
 \beta(u)=be^{-u}\mathbf 1_{u\ge0}.
\]
Here $(\beta*a)(\,\cdot-T)$ denotes a density translated to the right.
The recursion defines $a$ on successive intervals of length $T$. For $u\ge0$,
\[
 (\beta*a_0)(u)\le (b+b^3/4)e^u\le b^2\sinh(u+T)
\]
for all sufficiently large $T$. Induction gives $0\le a\le a_0$. Taking
Laplace transforms in $\operatorname{Re}z>1$ now gives
\[
 \int_{[0,\infty)} e^{-zu}\,da(u)=\frac{z^2+k^2}{(z-1)D(z)}.
\]

Take a real $\phi(s)=\widehat F(s/\pi)\in C_c^\infty(\mathbb R)$, and write
$\Psi(z)=\int_{\mathbb R}\phi(s)e^{zs}\,ds$, so $\Psi(2ix)=\pi F(x)$.
Move the line of integration in
$(2\pi i)^{-1}\int_{(0)}\Psi(z)R_T(z)\,dz$ from $0$ to $2$.
Both lines are oriented upwards. The residue $-\Psi(1)$ therefore
contributes $+\Psi(1)$ to the original integral. Since $0\le a\le a_0$,
\[
 \int_{[0,\infty)}e^{-2u}\,da(u)
 \le 1+b^2\int_0^\infty e^{-2u}\sinh u\,du=1+b^2/3.
\]
This bound and the rapid decay of $\Psi(2+iy)$ justify Fubini's
theorem on the new line. The horizontal integrals vanish since
$R_T(z)=O_T(1)$ for $0\le\operatorname{Re}z\le2$ and large
$|\operatorname{Im}z|$, while $\Psi$ decays rapidly there.
Fourier inversion in (9) gives
\[
\begin{aligned}
 \int_{\mathbb R}F(x)R_T(2ix)\,dx
 &=\int_{-\infty}^0 e^s\phi(s)\,ds-A\int_0^\infty e^s\phi(s)\,ds\\
 &\quad+\lambda\int_{[0,\infty)}\phi(T+u)\,da(u).
\end{aligned}
\]
All pairings here are finite by compact support.

Write $A(t)=b(t)e^{-t}/2$ and $\lambda(t)=(1+A(t))/b(t)$ with the same
parameterization. Since
\[
 k'(t)=-\frac{k(t)}{t+1/(1+k(t)^2)},
\]
one has $A'(t)\sim-A(t)$, $A''(t)=O(A(t))$, and
$|\lambda'(t)|+|\lambda''(t)|\ll t^{-3}$. Set $d=2e^{-T}$.
Choose $\eta=O(d^2)$ so that the uniform average over
$[T+\eta-d,T+\eta+d]$ satisfies $\mathbb E A(t)=A(T)$. Indeed, at
$\eta=0$ the discrepancy is $O(A(T)d^2)$ by Taylor's formula, and the
derivative in $\eta$ is asymptotic to $-A(T)$ for $|\eta|\le d$.
A second application of Taylor's formula gives
$\mathbb E\lambda(t)=\lambda(T)+O(d^2/T^3)$.

Average the pairing identity at these $t$, using the measure associated
with each parameter. On $s>0$ the first density is exactly $-Ae^s$.
Write $r(s)$ for the nonnegative density contributed by the remaining
term. Its continuous part is bounded by
$2e^{s-T+2d}\mathbf 1_{s\ge T-2d}$ since $a\le a_0$ at each parameter
and $b(t),\lambda(t)\to1$. The averaged atoms give density at most
$2/(2d)=e^T/2$ on the averaging interval and zero elsewhere.
As this interval lies in $[T-2d,T+2d]$, we have, for large $T$,
\[
 0\le e^{-s}r(s)\le 2e^{-T+2d}+\tfrac12 e^{2d}<1\qquad (s>0).
\]
Thus the full density belongs to $[-Ae^s,e^s]$. Its product with
$\phi(s)$ is at least $e^s(\phi(s)-(1+A)\phi(s)_+)$ for either sign of
$\phi(s)$. The modulus on the imaginary axis and the density result
\cite[Theorem~4(i)]{ref4} now give
$\mathcal C(A)\le2\mathbb E\lambda(t)=2\lambda+O(A^2/T^3)$.
Finally $T=L_A-\log 2+O(L_A^{-2})$ and
$k=\pi/(T+1)+O(T^{-4})$, giving the stated expansion.
\end{proof}

For example, taking $A=1/(h-1)$ gives
\[
 \mathcal C(A)^{-2}=\frac14+\frac{\pi^2}{4L^2}
 -\frac{\pi^2(1-\log 2)}{2L^3}+O(L^{-4}).
\]
This expansion by itself only describes the coefficient obtained by
first fixing $h$ and letting $q\to\infty$. The following section allows
the two parameters to vary together.

\section{The dependence on the index}

We assume GRH throughout this section. Let $g$ satisfy the hypotheses of
Section~2 for the explicit formula, including holomorphy and decay in a
strip wider than $|\operatorname{Im}t|\le1/2$ and compact support of
$\widehat g$. Suppose also that $g$ is even and nonnegative on $\mathbb R$,
$\widehat g(0)=1$, and $\int_{\mathbb R}g(t)\log(2+|t|)\,dt\ll_m1$.
Averaging (1) over the nonprincipal characters in $H^\perp$, using GRH
and $\|\widehat g\|_\infty\le1$, gives
\begin{equation}
 2\sum_{n\ge2}\frac{\Lambda(n)b(n)}{\sqrt n}\,
 W\left(\frac{\log n}{2}\right)\le Q+O_m(\sqrt Q),
 \qquad W(s)=\widehat g(s/\pi).
\end{equation}

\subsection{A sum of translates}
Write $v(x)=\sqrt2\sin(\pi x)\mathbf 1_{[0,1]}(x)$. Its autocorrelation
is the classical Odlyzko kernel, cf.\ \cite[Section~3.1]{ref12},
\[
 K(y)=\int_{\mathbb R}v(x)v(x+y)\,dx=
 \begin{cases}
 (1-|y|)\cos(\pi y)+\pi^{-1}\sin(\pi|y|)& |y|\le1,\\
 0& |y|>1.
 \end{cases}
\]
In particular $0\le K\le1$, $K(y)=1-\pi^2y^2/2+O(|y|^3)$, and
$K(1-u)\ll u^3$ for $u\ge0$. These two estimates control the primes
below and above the proposed bound, respectively.

Take $Q^2/32\le X\le Q^2$, $R=\tfrac12\log X$, $D=R-1$ and
$b_0=\min(B,D)=B+O(1)$, with $B$ as in Theorem~5. For $0\le j<m$ put
\[
 a_j=\sqrt{\frac2{m+1}}\sin\frac{(j+1)\pi}{m+1},\qquad
 f(u)=b_0^{-1/2}\sum_{j=0}^{m-1}a_jv\left(\frac{u-jD}{b_0}\right).
\]
The supports have disjoint interiors, hence $\|f\|_2=1$. The function
$g(t)=\pi^{-1}|\int_{\mathbb R} f(u)e^{-2itu}\,du|^2$ on the real
line extends to an entire function by using the product at $t$ and $-t$.
Two integrations by parts give $g(t)\ll_m b_0(1+b_0|t|)^{-4}$ on
$\mathbb R$. Its transform is
\[
 W(s)=\sum_{|j|<m}r^*_{|j|}K\left(\frac{s-jD}{b_0}\right),\qquad
 r_j^*=\sum_{k=0}^{m-1-j}a_ka_{k+j}.
\]
Here $r_0^*=1$, and $r_1^*=r_m$ by the sine addition formula with
$a_{-1}=a_m=0$. Every coefficient is nonnegative.

\begin{proof}[Proof of Theorem~5]
Suppose $\ell(q,H)>X$. Then $b(n)=1$ for $n\le X$ coprime to $q$.
In this range keep only the translate $j=1$, at a cost of $O(\sqrt Q)$
for the excluded primes. Partial summation using
$\sum_{n\le y}\Lambda(n)=y+O(\sqrt y\log^2(2y))$ gives
\[
\begin{aligned}
 \sum_{n\le X}\frac{\Lambda(n)}{\sqrt n}
 K\left(\frac{\frac12\log n-D}{b_0}\right)
 &=2\sqrt X\int_0^R e^{-u}K\left(\frac{1-u}{b_0}\right)\,du+O(U^3)\\
 &=2\sqrt X\left(1-\frac{\pi^2}{2B^2}+O(B^{-3})\right)+O(U^3).
\end{aligned}
\]
The weight and its derivative in $\log n$ are bounded uniformly.
The shift by $1$ uses $\int_0^\infty (1-u)^2e^{-u}\,du=1$.

For the tail put $S=(m-1)D+b_0$. For $s\ge0$ the cubic endpoint estimate
gives $W(s)\ll_m (S-s)_+^3/b_0^3$, where $x_+=\max(x,0)$. On each
interval $j\le S-\tfrac12\log n<j+1$, Chebyshev's estimate bounds the
unweighted sum of $\Lambda(n)/\sqrt n$ by $O(e^{S-j})$. Consequently
\[
 \frac1{h-1}\sum_{n>X}\frac{\Lambda(n)}{\sqrt n}
 W\left(\frac{\log n}2\right)
 \ll_m \frac{e^{S-L}}{b_0^3}\ll_m\frac Q{B^3},
\]
since $S\le(m-1)U+B\le U+L$. Also $\sqrt Q+U^3=o(Q/B^3)$ because
$B\le U$. Inserting both estimates into (10) yields
\[
 4r_m\sqrt X\left(1-\frac{\pi^2}{2B^2}+O_m(B^{-3})\right)\le Q.
\]
For large enough $C_m$, taking $X=Q^2(1+\pi^2/B^2+C_m/B^3)/(16r_m^2)$
gives a contradiction.
\end{proof}

\subsection{Why the cosine occurs}

The cosine bound for a positive definite function with a support
restriction is classical. See the Boas--Kac inequality in
\cite[Corollary~1 and (19)--(20)]{boaskac}. Here the tail integral
controls the terms beyond the truncation. We prove optimality in the
following restricted problem. Let $W$ be
continuous, even, nonnegative and positive definite, with $W(0)=1$, and
define
\[
 I(W)=\int_0^R e^{s-R}W(s)\,ds-e^{-L}\int_R^\infty e^{s-R}W(s)\,ds.
\]
If the second integral diverges, set $I(W)=-\infty$.
If $L/R\to\alpha\in(m-2,m-1)$ and $R\to\infty$, then
$\sup_W I(W)=r_m+o(1)$. The preceding construction with
$b_0=\min(R-1,L-(m-2)R)$ proves the lower bound by the same two integrals.
For the upper bound assume $I(W)\ge0$. For an integer $N\ge m$, positive
definiteness shows that
\[
 \sum_{|j|\le N}\left(1-\frac{|j|}{N+1}\right)W(js)e^{ij\theta}\ge0.
\]
Remove all terms with $|j|\ge m$ and increase the constant coefficient
by $2\sum_{j=m}^NW(js)$. The result is nonnegative, so Fej\'er's
coefficient inequality gives
\[
 \frac{N}{N+1}W(s)\le r_m\left(1+2\sum_{j=m}^N W(js)\right).
\]
Indeed, factor the polynomial as the squared modulus of a polynomial of
degree at most $m-1$ by Fej\'er--Riesz. The quotient of the real part
of the first coefficient by the constant term is bounded by the top
eigenvalue of the $m$-by-$m$ matrix with $1/2$ on the two adjacent
diagonals and zero elsewhere. Its eigenvector is $(a_j)$.
Integrate over $[R-\sqrt R,R]$ against $e^{s-R}\,ds$.
For $j\ge m$ the integral involving $W(js)$ is at most
$j^{-1}\exp(L+R-j(R-\sqrt R))=o(1)$, by $I(W)\ge0$ and $W\le1$.
The omitted initial segment costs at most $e^{-\sqrt R}$.
Let $R\to\infty$ and then $N\to\infty$. This proves the assertion for
these kernels only.

\subsection{Two uniform remainders}

Let $X\asymp Q^2$ and $R=\tfrac12\log X$. For compactly supported
$f_0\ge0$ of bounded variation with $\|f_0\|_2>0$, define
\[
 W(s)=\frac{\int_{\mathbb R}f_0(u)f_0(u+s)\,du}{\|f_0\|_2^2},
 \qquad
 g(t)=\frac{\left|\int_{\mathbb R}f_0(u)e^{-2itu}\,du\right|^2}
 {\pi\|f_0\|_2^2}.
\]
As in Section~7.1, $g$ is entire. Integration by parts in both factors
gives $g(z)\ll_{f_0,\sigma_0}(1+|z|)^{-2}$ for $|\operatorname{Im}z|\le\sigma_0$.
Suppose $W$ has bounded variation and support in $[-S,S]$, $S=O(U)$,
and $g(t)\ll t^{-2}$ for $|t|\ge1$. Then $\int_{\mathbb R}g=1$ and
(10) gives, if $\ell(q,H)>X$,
\begin{equation}
 4\sqrt X I(W)\le Q+O(\sqrt Q+U^3).
\end{equation}
The implied constant is uniform for fixed bounds on $S/U$, the total
variation of $W$ and $\sup_{|t|\ge1}|t|^2g(t)$. Indeed, use $b(n)=1$ up
to $X$ apart from the excluded primes, and $b(n)\ge-e^{-L}$ above it.
In partial summation the RH remainder multiplied by $n^{-1/2}$ is
$O((1+S)^2)$. The variation of the weight and integration of $dn/n$ cost
$O(1+S)$ in total. The missing primes cost $O(\sqrt Q)$.

First suppose $h\to\infty$, $h=o(Q)$. Use $A=e^{-L}$ and the function
$f$ and operator $H$ of Section~4.4. Put $S=R+T$, $v=f\mathbf 1_{[0,S/2]}$
and $f_0(u)=v(u)+v(S-u)$. Eventually $T<S/2<R$, so that
$N=\|v\|_2^2\asymp T^3$ and $\|f_0\|_2^2=2N$. The variation of $f_0$
is $O(T)$ and $\|f_0\|_1=O(T^2)$, which imply the required variation
bound for $W$ by convolution and $g(t)\ll1/(Tt^2)$. For $s>0$,
\[
 W(s)=\frac{(v*v)(S-s)}{2N}
 +\frac1N\int_{\mathbb R}v(u)v(u+s)\,du.
\]
The second term is nonnegative and vanishes for $s>R$. Substituting
$u+u'=S-s$ in the first term shows that
\[
 I(W)\ge\frac{\langle Hv,v\rangle}{2N}
 =\frac{\lambda}2+O(e^{T-R}/T^3).
\]
Indeed, the absolute row and column integrals of the kernel are at most
$1+Ae^T$, and
\[
 \langle(H-\lambda)v,v\rangle=\langle(H-\lambda)(v-f),v-f\rangle,
 \qquad \|v-f\|_2^2=e^{T-R}/2 .
\]
Using (11) and the expansion in Section~6 gives
\[
 \frac{\ell(q,H)}{Q^2}\le\frac14+\frac{\pi^2}{4L^2}
 -\frac{\pi^2(1-\log 2)}{2L^3}
 +O\left(L^{-4}+\frac{h}{QL^3}\right).
\]
For clarity, (11) bounds $X/Q^2$ by $1/(4\lambda^2)+O(h/(QL^3)+Q^{-1/2})$
whenever $\ell(q,H)>X$. Choosing $X/Q^2$ just above this bound, with
a sufficiently large absolute error constant, proves the assertion.

At the opposite extreme suppose $L/U\to\infty$. Take $S=L+U$ and
$W(s)=K(s/S)$, which is allowed in (10). The integral below $X$ is
\[
 \int_0^R e^{s-R}W(s)\,ds
 =1-\frac{\pi^2(R^2-2R+2)}{2S^2}+O((U/S)^3+Q^{-1}).
\]
The same partial summation up to $X$ costs $O(U^3)$. For the longer tail
use the cubic endpoint estimate directly, as in the proof of Theorem~5.
Its cost in (10) is $O(e^{S-L}/S^3)=O(Q/S^3)$. Consequently
\[
 \frac{\ell(q,H)}{Q^2}\le\frac1{16}
 \left(1+\frac{\pi^2U^2}{(L+U)^2}
 +O\left(\frac{U}{(L+U)^2}+\left(\frac{U}{L+U}\right)^3+Q^{-1/2}\right)\right).
\]

\subsection{The first transition in the upper bound}

\begin{proposition}
Assume GRH and $\liminf h/Q\ge\rho>1/4$. Let $0<p<1/\sqrt2$ be
determined by
\[
 k=\sqrt{1-2p^2},\qquad b=\frac{\arctan(p/k)}k,\qquad
 8\rho=e^{2b}(1+p)^2+1-p^2 .
\]
Then $\limsup\ell(q,H)/Q^2\le(1-p^2)/4$. In particular the limsup is
less than $0.20359$ when $\rho=1$.
\end{proposition}

\begin{proof}
The expression for $8\rho$ increases strictly from $2$ to infinity,
as is seen by differentiating and using $b'(p)>0$. Take
$c>(1-p^2)/4$, $X=cQ^2$, $R=\tfrac12\log X$. We construct three
functions centered at $0,R,2R$. Define the profiles by
\[
 \begin{gathered}
 w(y)=\begin{cases}
 \cos(ky)& |y|\le b,\\
 \cos(kb)e^{-p(|y|-b)}& |y|>b,
 \end{cases}
 \qquad v=2\sqrt c\,w,\\[4pt]
 \psi(x)=(1-p^2)\mathbf 1_{x\ge-b}\int_{-b}^x e^{u-x}w(u)\,du.
 \end{gathered}
\]
Both profiles are nonnegative and decay exponentially. For
$J(y)=\int_0^\infty e^{-t}\psi(y+t)\,dt$ and
$P=\int_{\mathbb R}e^{-x}\psi(x)\,dx$, we claim
\[
 J(y)+J(-y)=w(y),\qquad P=2\rho\int_{-\infty}^{-b}e^uw(u)\,du,
 \qquad 2\|\psi\|_2^2=(1-p^2)(\|w\|_2^2-P^2/\rho).
\]
Indeed $J'=J-\psi$, and the operator $1-\partial_y^2$ applied to
$J(y)+J(-y)$ gives $(1-p^2)w(y)(\mathbf 1_{y>-b}+\mathbf 1_{y<b})$.
This is also its value on $w$, with no point masses since $k\tan(kb)=p$.
Decay at both ends gives equality. Next
\[
 P=\frac{1-p^2}2\int_{-b}^\infty e^{-u}w(u)\,du
 =\frac{\cos(kb)}4\big((1+p)e^b+(1-p)e^{-b}\big),
\]
which gives the second identity by the equation for $\rho$. Finally,
Fubini gives $\|\psi\|_2^2=(1-p^2)\int_{-b}^\infty w(y)J(y)\,dy$.
The full integral is $\|w\|_2^2/2$ by symmetry and the omitted part is
$P^2/(2\rho)$ since $J(y)=e^yP$ for $y<-b$.

Truncate $\psi,v$ to $[-R/4,R/4]$, denoting the results by $\psi_R,v_R$,
and use the normalized autocorrelation of
\[
 f_0(u)=\psi_R(u)+v_R(u-R)+\psi_R(2R-u).
\]
Its squared norm tends to $N=2\|\psi\|_2^2+\|v\|_2^2$. The support of $W$
is in $[-2R-2b,2R+2b]$. The uniform $L^1$ and variation bounds on the
three pieces ensure the hypotheses of (11). In the first integral of
$I(W)$ put $s=R-t$. For fixed $t\ge0$ only adjacent pieces contribute
in the limit, with numerator $2\int_{\mathbb R}v(y)\psi(y+t)\,dy$.
Thus the integral tends to $2\langle v,J\rangle/N=\langle v,w\rangle/N$.
In the tail put $s=2R-t$. For fixed $t\ge-2b$ the two outer pieces give
the limiting numerator $(\psi*\psi)(t)$. Dominated convergence in both
integrals follows from $0\le W\le1$ and the factor $e^{-t}$.
Since $e^{R-L}=\sqrt c\,Q/(h-1)$, the hypothesis on $h/Q$ gives
$\limsup e^{R-L}\le\sqrt c/\rho$. Consequently the subtracted integral
including its multiplier is
\[
 e^{R-L}(P^2/N+o(1))\le\frac{\sqrt c\,P^2}{\rho N}+o(1).
\]
If $\ell(q,H)>X$ infinitely often, (11) would imply
\[
 4c(\|w\|_2^2-P^2/\rho)\le2\|\psi\|_2^2.
\]
By the third identity the factor $\|w\|_2^2-P^2/\rho$ equals
$2\|\psi\|_2^2/(1-p^2)>0$. Dividing by this factor gives $4c\le1-p^2$,
contrary to our choice of $c$.

For $\rho=1$ put $p_0=0.43086$. At $p=p_0$ the alternating series for
$\arctan(p_0/k)$ through degree $25$ gives $2b<1.2555$. For $z=1.2555$
bound $e^z$ by the sum through degree $12$ plus $z^{13}/(13!(1-z/14))$.
This gives $e^{2b}(1+p_0)^2+1-p_0^2<7.999761<8$, hence $p>p_0$ and
$(1-p^2)/4<0.2035899151<0.20359$. The rational comparisons are also
verified in \texttt{verify\_constants.py}.
\end{proof}

The transition concerns the leading coefficient in our upper bounds.
Indeed, fix any $\rho>0$ and set
\[
 a_j=\left\lfloor\frac{2\cdot3^j}{\rho\log3}\right\rfloor,\qquad
 q_j=3^{a_j},\qquad
 H_j=\{u\in(\mathbb Z/q_j\mathbb Z)^\times:u\equiv1\pmod{3^{j+1}}\}.
\]
For large $j$ we have $a_j\ge j+1$, so reduction on units modulo
$3^{j+1}$ is surjective. Thus $h_j=\varphi(3^{j+1})=2\cdot3^j$ and
$h_j/\log q_j\to\rho$. Since $2$ is a unit outside $H_j$, we have
$\ell(q_j,H_j)=2$.

\section{Small primes outside a subgroup without GRH}

For fixed $k_0\ge2$ and $\eta>0$, Pollack \cite[Theorem~2.7]{ref18}
shows that $N_H(q^{1/(4u_{k_0})+\eta})>q^\kappa$ for every subgroup
of index $h\ge k_0$ and every $q>q_0$. Here the Dickman function takes
the value $1/k_0$ at $u_{k_0}$, and both $q_0$ and $\kappa>0$ depend
on $k_0,\eta$. For $h\ge q^\alpha$, Theorem~6 counts primes up to a
constant times $(\log q)^{1/\alpha}$, uniformly for $\alpha$ in compact
subintervals of $(0,1)$. Bourgain, Konyagin and Shparlinski \cite{ref2}
use smooth numbers and rational height to study small elements of
cosets modulo a prime.

To see the scale already available from the product count behind
\cite[Corollary~3]{ref2}, take $q$ prime, fix $0<\alpha<1$ and suppose
$h\ge q^\alpha$. Write $y=cQ^{1/\alpha}$ with $c>0$ fixed,
$s=\pi(y)$ and $r=\lfloor\log(q/2)/\log y\rfloor$. If all primes up
to $y$ lie in $H$, then the products of at most $r$ of them, allowing
repetitions, are distinct modulo $q$ when indexed by their exponent
vectors. Indeed each product is at most $q/2$. Thus
$\binom{s+r}{r}\le |H|\le q^{1-\alpha}$. Since $s/r\sim y/Q\to\infty$,
Stirling's formula gives
\[
 \log\binom{s+r}{r}=(1-\alpha)Q+
       \frac{Q}{\log y}\big(1+\alpha\log c+o(1)\big).
\]
This gives a contradiction for $c>e^{-1/\alpha}$. By counting the
numerator and denominator together and retaining two further terms,
we obtain the smaller leading coefficient $(\alpha/(2e))^{1/\alpha}$,
the correction in Theorem~6 and a count at the endpoint
$\delta=(1-\lambda^{-\alpha})^{1/\alpha}$. The argument below
works for composite moduli as well.

\subsection{A comparison by ordering the primes}

Take $y=cQ^{1/\alpha}$ with $c$ in a compact subinterval of $(0,\infty)$.
In this section $0\le\delta\le1-\eta$ for some fixed $\eta>0$.
Suppose $N_H(y)\le\pi_q(\delta y)$. There are then at least
$\pi_q(y)-\pi_q(\delta y)$ available primes up to $y$ in $H$.
Send the primes
\[
 \mathcal P=\{p:\delta y<p\le y,\ p\nmid q\}
\]
in increasing order to the same number of smallest available primes
in $H$. If $p_i$ is the $i$th prime of $\mathcal P$ in increasing order,
the number of available primes in $H$ up to $p_i$ is
\[
 \pi_q(p_i)-N_H(p_i)\ge\pi_q(p_i)-N_H(y)
 \ge\pi_q(p_i)-\pi_q(\delta y)=i .
\]
Thus the $i$th image is no larger than $p_i$.

Let $M$ count reduced fractions $a/b$ with $1\le a,b\le\sqrt{q/2}$
and $(a,b)=1$, where $a$ and $b$ are squarefree and composed of primes
in $\mathcal P$. The injection on primes preserves coprimality and both
height bounds. By unique factorization it induces an injection on these
rational numbers. Their images remain distinct modulo $q$. Indeed, if
two images $a_1/b_1$ and $a_2/b_2$ agree modulo $q$, their denominators
are units and $q\mid a_1b_2-a_2b_1$. Since both cross-products are
positive and at most $q/2$, they must be equal. All images lie in $H$.
We therefore have
\begin{equation}
 \log M\le\log |H|\le(1-\alpha)Q .
\end{equation}

\subsection{Counting the fractions}

Write $D=\log y=U/\alpha+\log c$ and put
\[
 I(t)=\int_\delta^1 u^{t-1}\,du=\frac{1-\delta^t}{t},\qquad
 F(t)=\log I(t).
\]
All estimates below are uniform for $\epsilon\le\alpha\le1-\epsilon$,
$c$ in a fixed compact subinterval of $(0,\infty)$ and
$0\le\delta\le1-\eta$. For $|\beta-\alpha|\le\epsilon/4$ set $s=1-\beta$.
Choose independently at each $p\in\mathcal P$ whether $p$ divides $a$,
divides $b$, or divides neither, with respective weights $p^{-s},p^{-s},1$.
The normalizing factor and the common mean of $\log a$ and $\log b$ are
\[
 Z=\prod_{p\in\mathcal P}(1+2p^{-s}),\qquad
 \mu(\beta)=\sum_{p\in\mathcal P}\frac{p^{-s}\log p}{1+2p^{-s}}.
\]

\begin{lemma}
For all sufficiently large $q$ there is a unique $\beta$ in the indicated
interval with $\mu(\beta)=Q/2-2Q^{2/3}$. At this value,
\begin{equation}
 2y^\beta e^{F(\beta)}=Q(1+O(U^{-5})),
\end{equation}
and the number $M$ of reduced fractions satisfies
\[
 \log M\ge sQ+\frac QD\left(1-\frac{F'(\beta)}D+
 \frac{F''(\beta)+F'(\beta)^2}{D^2}+O(D^{-3})\right).
\]
\end{lemma}

\begin{proof}
Both $\beta$ and $s$ are at least $3\epsilon/4$. In $\mu$ and $\log Z$
we first replace the summands by $p^{-s}\log p$ and $2p^{-s}$,
respectively, and restore the primes dividing $q$. The quadratic errors
are bounded by
\[
 \sum_{n\le y}n^{-2s}\log(2n)\ll (1+y^{(2\beta-1)_+})D^2.
\]
For the omitted primes, partial summation with
$\sum_{p\le x}\log p\ll x$ gives
\[
 \sum_{p\mid q}p^{-s}\log p\le\sum_{p\le Q}p^{-s}\log p
 +Q^{-s}\sum_{p\mid q}\log p\ll Q^\beta.
\]
The range $p\le\sqrt y$ contributes $O(y^{\beta/2}D)$. After division
by $y^\beta$, the three errors together are
\[
 \ll D^2 y^{-\min(\beta,1-\beta)}+Q^{-\beta(1/\alpha-1)}
 +Dy^{-\beta/2}\ll Q^{-\nu}
\]
for some $\nu=\nu(\epsilon)>0$. This also covers $\beta=1/2$.

On $\max(\delta y,\sqrt y)<t\le y$ the prime number theorem with a fixed
logarithmic saving of order eight and partial summation replace the two
sums by integrals of $t^{\beta-1}$ and $2t^{\beta-1}/\log t$, with
errors $O(y^\beta D^{-6})$. Thus
$\mu(\beta)=y^\beta I(\beta)(1+O(D^{-6}))$, since $I(\beta)$ is bounded
above and away from zero. The ratio $\mu(\beta)/Q\asymp Q^{\beta/\alpha-1}$
tends to zero at $\alpha-\epsilon/4$ and to infinity at $\alpha+\epsilon/4$.
Strict monotonicity gives the required parameter and (13).

In the second integral set $t=yu$. For $u\ge y^{-1/2}$,
\[
 \frac{D}{D+\log u}=1-\frac{\log u}D+\frac{(\log u)^2}{D^2}
 +O\left(\frac{|\log u|^3}{D^3}\right).
\]
The moments $\int_0^1 u^{\beta-1}|\log u|^j\,du=j!/\beta^{j+1}$ are
uniformly bounded for each fixed $j$, as are the derivatives of $F$ of
each fixed order. Extending the first three integrals down to $\delta$
when $\delta<y^{-1/2}$ costs $O(y^{-\beta/2})$ after the indicated
powers of $D$ are included. This justifies the expansion also at
$\delta=0$, where $F(t)=-\log t$. By (13),
\[
 \log Z=\frac QD\left(1-\frac{F'(\beta)}D
 +\frac{F''(\beta)+F'(\beta)^2}{D^2}+O(D^{-3})\right).
\]

Each logarithm has variance at most $D\mu(\beta)\ll QD$. Applying
Chebyshev's inequality separately and taking a union bound gives
probability at least $1-O(DQ^{-1/3})$ that both lie in
$[Q/2-3Q^{2/3},Q/2-Q^{2/3}]$. The upper endpoint is below
$\log\sqrt{q/2}$, so each such pair defines a fraction counted by $M$.
Its probability is $(ab)^{-s}/Z\le\exp(-sQ+6sQ^{2/3})/Z$. Hence
$\log M\ge sQ+\log Z-O(Q^{2/3})$, and $Q^{2/3}=o(Q/D^4)$ gives the
claim.
\end{proof}

\subsection{The size of the excess}

Put $\tau=\log(2c^\alpha)+F(\alpha)$, $\theta=\alpha-\beta$,
$f=F'(\alpha)$ and $V=F''(\alpha)$. Equation (13) yields
\[
\begin{aligned}
 \theta D&=\tau+F(\alpha-\theta)-F(\alpha)+O(U^{-5})\\
 &=\tau-\frac{f\tau}D+\frac{f^2\tau+V\tau^2/2}{D^2}+O(D^{-3}).
\end{aligned}
\]
Here $\theta=O(1/D)$ follows first from the boundedness of $F$.
In Lemma~1 the linear term in the expansion of $F'(\beta)$ contributes
a further term of order $D^{-2}$, since
\[
 -\frac{F'(\beta)}D=-\frac fD+\frac{V\tau}{D^2}+O(D^{-3}).
\]
Substitution in the lower bound for $\log M$ gives
\begin{equation}
 \frac DQ\big(\log M-(1-\alpha)Q\big)
 \ge(\tau+1)\left(1-\frac fD+\frac{f^2}{D^2}\right)
 +\frac V{D^2}\left(1+\tau+\frac{\tau^2}2\right)+O(D^{-3}).
\end{equation}
The number $V$ is the variance of $\log u$ for the density proportional
to $u^{\alpha-1}$ on $[\delta,1]$. Hence it is bounded away from zero
by compactness, including at $\delta=0$.

\medskip
\noindent\textit{The least prime.}
Take $\delta=0$, so $F(t)=-\log t$ and $V=1/\alpha^2$. Choose
\[
 y=Y_\alpha\exp\left(-\frac1{2\alpha U^2}+\frac{C_\epsilon}{U^3}\right).
\]
Then $\tau+1=-1/(2U^2)+\alpha C_\epsilon/U^3$ and
$D=U/\alpha+O_\epsilon(1)$. Since
$1+\tau+\tau^2/2=(1+(\tau+1)^2)/2$, the two leading terms on the
right of (14) combine to give
\[
 -\frac1{2U^2}+\frac{\alpha C_\epsilon}{U^3}+\frac1{2\alpha^2D^2}
 +O_\epsilon(U^{-3})=\frac{\alpha C_\epsilon+O_\epsilon(1)}{U^3}.
\]
The implied constant can be fixed before $C_\epsilon$. Indeed, fix a
compact interval containing all $(\alpha/(2e))^{1/\alpha}$ in its
interior and restrict to $U\ge\max(1,C_\epsilon)$, so
$|\tau+1|\le2/U^2$ and $c$ is in that interval for all large $q$.
Taking $C_\epsilon$ sufficiently large yields a contradiction to (12).
Thus $N_H(y)>0$, proving the first bound.

\medskip
\noindent\textit{The count at a fixed multiple of $Y_\alpha$.}
For fixed $\lambda>1$ take $y=\lambda Y_\alpha$ and
$\delta=(1-\lambda^{-\alpha})^{1/\alpha}$. By compactness,
$\delta\le1-\eta$ with $\eta>0$ depending on $\epsilon,\lambda$.
Now $\tau+1=\log(\lambda^\alpha(1-\delta^\alpha))=0$ exactly.
The right side of (14) is $V/(2D^2)+O(D^{-3})>0$, again contradicting
(12). Hence $N_H(y)>\pi_q(\delta y)$. Both counts are integers, so
$N_H(y)\ge\pi_q(\delta y)+1$. This proves Theorem~6.\hfill$\square$

\clearpage
\subsection{Several prescribed cosets}

The same argument gives a dispersion statement. Fix $\alpha\in(0,1)$,
$\lambda>1$ and $0<\delta<(1-\lambda^{-\alpha})^{1/\alpha}$.
If $h\ge q^\alpha$, there is a constant $c_0>0$ depending only on these
parameters such that any union of at most $c_0Q/U$ cosets misses at
least $\pi_q(\delta y)+1$ primes coprime to $q$ up to
$y=\lambda Y_\alpha$, for all large $q$.

Suppose that at most $\pi_q(\delta y)$ primes counted by $\pi_q(y)$
are missing from a union of $m\ge1$ cosets $g_iH$. As in Section~8.1,
map the primes of $\mathcal P$ in order to the smallest available primes
in the union. The $M$ fractions still have distinct images modulo $q$.
Since each original prime exceeds $\delta y$ and $ab\le q/2$, the
numerator and denominator together have at most
$R=\lfloor Q/\log(\delta y)\rfloor$ prime factors for large $q$.

For each $i$, let $e_i$ and $f_i$ count the numerator and denominator
factors sent to $g_iH$. The image lies in
$(\prod_{i=1}^m g_i^{e_i-f_i})H$. There are at most
$\binom{R+2m}{2m}$ nonnegative integer vectors with
$\sum_i(e_i+f_i)\le R$, and each coset has at most $q^{1-\alpha}$
elements. Since $R\ll Q/U$ and $m\le c_0Q/U$, for $0<c_0<1/2$ we obtain
\[
 \log M-(1-\alpha)Q
 \le\log\binom{R+2m}{2m}
 \le 2m\log\big(e(1+R/(2m))\big)
 \ll c_0\log(1/c_0)\frac Q U .
\]
On the other hand $\tau+1=\log(\lambda^\alpha(1-\delta^\alpha))>0$,
so (14) gives $\log M-(1-\alpha)Q\gg Q/U$ independently of $c_0$.
Taking $c_0$ sufficiently small gives the contradiction.

\medskip
\noindent\textit{The endpoint.}
When $\delta=(1-\lambda^{-\alpha})^{1/\alpha}$ the same
conclusion holds for any union of at most $c_1Q/(U^3\log U)$ cosets,
where $0<c_1<\alpha^3 V/8$ is fixed and $V=F''(\alpha)$ is evaluated
at this $\delta$. Indeed $\tau=-1$ and $D=U/\alpha+O(1)$, so (14) gives
\[
 \log M-(1-\alpha)Q\ge
   \left(\frac{\alpha^3V}{2}+o(1)\right)\frac{Q}{U^3}.
\]
The bound $\log M-(1-\alpha)Q\le 2m\log(e(1+R/(2m)))$ still applies.
Its right side is increasing in $m$. At
$m=c_1Q/(U^3\log U)$ its logarithmic factor is at most
$2\log U+\log\log U+O(1)$ since $R\ll Q/U$. Thus the upper bound for
the same difference is $(4c_1+o(1))Q/U^3$, a contradiction.

\clearpage
\section{The edge of the critical strip}

We assume GRH for the $L$-function in Theorem~7, with RH alone
sufficing for $\zeta$. In this section write $\mathcal Q=q(|t|+3)$,
$Y=\log\mathcal Q$, $V=\log Y$ and $s=\sigma+it$. We first explain
the choice of smoothing. For the nonnegative weight
$1-e^{-u}(1+u+u^2/2)$ on $u\ge0$, extended by zero, the Mellin kernel
is $1/(w(w+1)^3)$. Its loss in the prime sum is $3$, and the bound
for the sum of the absolute values of the zero terms at $x=Y^2$ is
$2+O(1/V)$. This already gives the additive term $-1$. A small
negative part of the weight gives a further strict improvement.

\subsection{A two-sided weight}

Put $m_0=1/30$, $a=34/45$, $b=9/10$, and set
\[
 W(u)=
 \begin{cases}
  0, & u\le-b,\\
  m_0u(1+u/b)^{5/2}, & -b<u<0,\\
  1-e^{-u}\bigl(1+(1-m_0)u+au^2/2\bigr), & u\ge0 .
 \end{cases}
\]
This function is $C^1$. On the positive half-line it lies between
$0$ and $1$, by comparison with the series for $e^u$. Define
$K(w)=\int_{\mathbb R} W(u)e^{-wu}\,du$ for $\operatorname{Re}w>0$.
Its meromorphic continuation to $\operatorname{Re}w>-1$ is
\[
 K(w)=\frac1w-\frac1{w+1}-\frac{1-m_0}{(w+1)^2}
       -\frac{a}{(w+1)^3}
       +m_0\int_{-b}^0 u(1+u/b)^{5/2}e^{-wu}\,du .
\]
It has residue $1$ at zero. The identity
\[
 w(w+1)K(w)=\int_{\mathbb R}(W''+W')(u)e^{-wu}\,du
\]
follows first by integration by parts on the original half-plane
and then by continuation. The function $W''+W'$ is piecewise
smooth, zero below $-b$ and exponentially decreasing at $+\infty$.
It has bounded variation, since the only endpoint singularity of
its ordinary derivative is $O((u+b)^{-1/2})$ on the right of $-b$.
The same variation estimate applies after multiplication by
$e^{-\operatorname{Re}(w)u}$ or $u e^{-\operatorname{Re}(w)u}$ in
any fixed closed vertical substrip of $\operatorname{Re}w>-1$.
Thus $K(w),K'(w)\ll(1+|\operatorname{Im}w|)^{-3}$ there, away from
the pole.

Write $D_0=\int_{\mathbb R}(|W(u)|-\mathbf 1_{u>0})\,du$.
Direct integration gives
\[
 D_0=-2-a+(1+4b^2/63)m_0=-2-a+\frac{184}{175}m_0,
 \qquad \int_{\mathbb R}e^u(W''(u)+W'(u))^2\,du=E .
\]
Indeed the positive half contributes $(1-m_0)^2+a^2$ to the last
integral. On the negative half put $u=-br$. Then
\[
 W''(-br)=\frac{5m_0}{2b}(1-r)^{1/2}(2-7r/2),\qquad
 \int_{-b}^0 e^u\bigl(2W'W''+(W')^2\bigr)\,du
 =\bigl[e^u(W')^2\bigr]_{-b}^0=m_0^2 .
\]
This gives precisely the integral in Theorem~7. With
$D(v)=1/4+v^2$, Plancherel and Cauchy's inequality give
\begin{equation}
\begin{aligned}
 C_K&=\frac1{2\pi}\int_{\mathbb R}|K(-1/2+iv)|\,dv\\
 &\le
 \left(\frac1{2\pi}\int_{\mathbb R}D(v)^{-2}\,dv\right)^{1/2}
 \left(\frac1{2\pi}\int_{\mathbb R}D(v)^2|K(-1/2+iv)|^2\,dv\right)^{1/2}
 =\sqrt{2E}.
\end{aligned}
\end{equation}
Here $|w(w+1)|=D(v)$ on $w=-1/2+iv$. The continuation identity
above is important since $W$ itself does not decay at $+\infty$.

\clearpage
\subsection{The zero sum and the contour shift}

Let $\rho=1/2+i\gamma_\rho$ run over the nontrivial zeros of
$\mathcal L$, counted with multiplicity. Uniformly for $0\le u\le1/8$,
\begin{equation}
 \sum_\rho \left|K\bigl(-1/2-u+i(\gamma_\rho-t)\bigr)\right|
 \le Y\bigl(C_K+O(V^{-1}+u)\bigr).
\end{equation}
For a primitive nonprincipal $\chi$ put $\mathfrak a=(1-\chi(-1))/2$
and $S(y,\chi)=\pi^{-1}\arg L(1/2+iy,\chi)$, continuing horizontally
from the Euler product. The counting measure of the ordinates satisfies
\[
 dN_\chi(y)=\frac{1}{2\pi}\left(\log\frac q\pi+
 \operatorname{Re}\frac{\Gamma'}{\Gamma}
 \left(\frac{1/2+\mathfrak a+iy}{2}\right)\right)dy+dS(y,\chi).
\]
Indeed, by the functional equation a fixed phase makes the completed
function real on the critical line. Its argument is constant between
zeros and jumps by $\pi$ times the multiplicity at each zero, including
a central zero. We average the two limits there and count endpoint
zeros with half weight. Stirling's formula gives the smooth density
$(2\pi)^{-1}\log(q(|y|+3))+O(1)$.

For $\zeta$ use $q=1$, $\mathfrak a=0$ and
$S(y)=\pi^{-1}\arg\zeta(1/2+iy)$ for $y\ne0$. As $(s-1)\zeta(s)>0$
on $[1/2,\infty)$ by the alternating series and continuity at $1$,
$S(0^-)=1$ and $S(0^+)=-1$. Set $S(0)=0$ and replace $dS$ by
$d(S+\operatorname{sgn} y)$ to cancel this jump.

For $y>0$ horizontal continuation gives $S(-y,\chi)=-S(y,\bar\chi)$.
Thus \cite[Theorem~5 and Example~8]{ref3} applied to $\chi$ and
$\bar\chi$ gives on the whole line, by averaging at zero,
\[
 |S(y,\chi)|\ll\frac{\log(q(|y|+3))}{\log\log(q(|y|+3))}
\]
with an absolute adjustment for bounded arguments. The same estimate
holds for $\zeta$. Against $|K(-1/2+iv)|$, integration by
parts gives error $O(Y/V)$ since the weight and its almost
everywhere defined derivative are $O((1+|v|)^{-3})$ and
\[
 \bigl|\log(q(|t+v|+3))-Y\bigr|\le\log(1+|v|/3).
\]
For instance, on $|v|\le Y^2$ the argument bound is $O(Y/V)$, and
the complement is handled by $O(Y+\log(2+|v|))$. Changing the real
part by $u$ costs $O(uY)$ by the bound for $K'$ and the standard
unit-interval zero count. This proves (16).

Choose
\[
 x=(E/2)Y^2,\qquad Z=\log x=2V+\log(E/2).
\]
With $\lambda(n)=\chi(n)$ for a Dirichlet $L$-function and
$\lambda(n)=1$ for $\zeta$, Mellin inversion gives, for
$1\le\sigma\le9/8$,
\begin{equation}
 -\frac{\mathcal L'}{\mathcal L}(s)
 =\sum_{2\le n\le ex}\frac{\Lambda(n)\lambda(n)}{n^s}W(\log(x/n))
  +\sum_\rho x^{\rho-s}K(\rho-s)
  +O\bigl(Yx^{1/4-\sigma}+\mathcal P(s)\bigr),
\end{equation}
where $\mathcal P=0$ for a nonprincipal character and
$\mathcal P(s)=x^{1-\sigma}|K(1-s)|\ll(1+|t|)^{-3}$ for $\zeta$
in the limiting range. Indeed, integrate
$-(\mathcal L'/\mathcal L)(s+w)K(w)x^w$ on $\operatorname{Re}w=1$
and shift to $\operatorname{Re}(s+w)=1/4$. Only the kernel pole at
zero, the nontrivial zeros and the possible pole at $1$ intervene.
The new line lies to the right of $\operatorname{Re}w=-1$. The
standard partial fraction expansion on the new line gives
$(\mathcal L'/\mathcal L)(1/4+iy)\ll\log(q(|y|+3))$ under GRH.
For the horizontal segments choose ordinates in successive unit
intervals at distance $\gg1/\log(q(|y|+3))$ from all zero ordinates,
using the unit-interval count. The resulting logarithmic derivative
is $O(\log^2(q(|y|+3)))$, sufficient by cubic decay.

At $\sigma=1$ the zero term is bounded by $2+O(1/V)$ by
(15)--(16). On integrating from $1$ to $9/8$ its contribution in
modulus is at most
\[
 \frac{Y}{\sqrt x}\int_0^{1/8}e^{-uZ}\bigl(C_K+O(V^{-1}+u)\bigr)\,du
 \le\frac2Z+O(Z^{-2}).
\]
For $\sigma\ge9/8$ compare the smoothed and unsmoothed absolutely
convergent series directly. The integral of the absolute difference
is $O(x^{-1/8}(1+Z^2))$, by
$|1-W(\log(x/n))|\ll(n/x)(1+Z^2)$ for $n\le x$ and boundedness
otherwise. The contour error in (17) is also $O(Z^{-2})$. Writing
\[
 S_x=\sum_{2\le n\le ex}\frac{\Lambda(n)\lambda(n)}{n^{1+it}\log n}
                     W(\log(x/n)),
\]
we have proved $|\log\mathcal L(1+it)-S_x|\le2/Z+O(Z^{-2})$,
using the branch obtained by horizontal continuation from the right.

\subsection{The prime sums and the reciprocal}

The two estimates needed for the absolute weights are
\begin{align}
 \sum_{n\ge2}\frac{\Lambda(n)}n |W(\log(x/n))|
    &=Z-\gamma+D_0+O(Z^{-1}),\\
 \sum_{n\ge2}\frac{\Lambda(n)}{n\log n}|W(\log(x/n))|
    &=\log Z+\gamma+\frac{D_0}Z+O(Z^{-2}).
\end{align}
To see this, subtract the sharp cutoff $n<x$. For the sharp sums,
partial summation with the classical error term in the prime
number theorem gives remainders smaller than any fixed negative
power of $Z$. The Laurent expansion of $-\zeta'/\zeta$ at $1$
gives the constant $-\gamma$ in the first sum. For the second,
on a right half-neighbourhood of $1$ choose compatible branches
so that
\[
 \log\zeta(s)=-\log(s-1)+\log\bigl((s-1)\zeta(s)\bigr),
\]
where the last term extends holomorphically across $1$. To identify
the constant directly, Mertens' product formula gives
\[
 \sum_{2\le n<x}\frac{\Lambda(n)}{n\log n}
 =-\sum_{p<x}\log(1-1/p)+O(x^{-1/2})
 =\log Z+\gamma+o(1).
\]
Indeed the omitted powers $p^j\ge x$ with $p\le\sqrt x$ contribute
$O(1/x)$ per prime, while those with $\sqrt x<p<x$ contribute
$O(\sum_{p>\sqrt x}p^{-2})$ in total.

For the difference write $G(u)=|W(u)|-\mathbf 1_{u>0}$. The part
$n<\sqrt x$ costs $O(x^{-1/2}(1+Z^2))$. On $[\sqrt x,ex]$ partial
summation replaces the measure with masses $\Lambda(n)$ by Lebesgue
measure with error $O(Z^{-3})$, since $G$ is bounded and has bounded
variation and the prime number theorem has a saving of every log
power. The resulting integrals are $\int_{-1}^{Z/2}G(u)\,du$ and
$\int_{-1}^{Z/2}G(u)/(Z-u)\,du$. Use
$\int_{\mathbb R}(1+|u|)|G(u)|\,du<\infty$ and exponential decay
for $u>0$.

For the upper bound on $\operatorname{Re} S_x$, (19) suffices.
For $-\operatorname{Re}S_x$ the prime powers restore the factor
$1/\zeta(2)$. For $p\le x^{1/3}$ replace the weights on all powers
of $p$ by $1$, both in $S_x$ and in (19), extending the series to
infinity. For $p^j\le x$ each error is $O((1+Z^2)/(jx))$. For
powers beyond $x$ the geometric tail is $O(1/x)$ per prime. Thus
the total cost is $O(x^{-2/3}(1+Z^3))$. With $z=\lambda(p)p^{-it}$,
the completed local contribution to $-\operatorname{Re}S_x$ is
$\log|1-z/p|\le\log(1+1/p)$. Its difference from the completed
absolute sum is at most $\log(1-1/p^2)$. For larger primes simply
take absolute values. Hence
\[
 -\operatorname{Re}S_x\le\log Z+\gamma+\frac{D_0}Z-\log\zeta(2)
                            +O(Z^{-2}).
\]
Combining both signs with the integrated zero bound gives
\[
 \log\max\{|\mathcal L(1+it)|,\zeta(2)/|\mathcal L(1+it)|\}
 \le\log Z+\gamma+\frac{D_0+2}Z+O(Z^{-2}).
\]
Exponentiation proves the first assertion of Theorem~7. The second
follows from (17) at $\sigma=1$ and (18). In both cases the new
additive term is $D_0+2+\log(E/2)=-\kappa$. For the numerical
inequality majorize $e^{-br}$ in $E$ by its degree $12$ Taylor
polynomial. The rational upper bound so obtained for $E/2$ is
smaller than
\[
 \sum_{j=0}^{13}\frac{(a-184m_0/175-1.000848)^j}{j!}
 <\exp(a-184m_0/175-1.000848).
\]
The verification in \texttt{verify\_constants.py} also gives the
interval used for the comparison in Section~1,
\[
 1.00084802995764<\kappa<1.00084802995765 .
\]
It bounds the exponential in $E$ by its Taylor polynomials of
degrees $21$ and $20$, then uses the first twenty terms of
$-\log x=2\sum_{j\ge0}r^{2j+1}/(2j+1)$, with $x=E/2$ and
$r=(1-x)/(1+x)$. The remaining sum is at most
$2r^{41}/(41(1-r^2))$. This completes the proof of Theorem~7.\hfill$\square$

\subsection{Two consequences for primitive characters}

We record two applications at $t=0$, now with $U=\log\log q$.
First, let $\arg L(1,\chi)$ be obtained along the real axis from
$+\infty$, and put
\[
 C_2=\gamma+\sum_p\bigl(\arcsin(1/p)+\log(1-1/p)\bigr).
\]
The same calculation gives the following refinement of
\cite[Corollary~2.6]{ref13},
\[
 |\arg L(1,\chi)|\le\log U+C_2+\log2-\frac{\kappa}{2U}+O(U^{-2}).
\]
Indeed the disk of radius $1/p$ about $1$ subtends a half-angle
$\arcsin(1/p)$ at the origin. This bounds either sign of the
imaginary part of the completed logarithm at $p$. Subtracting the
absolute sum for $p\le x^{1/3}$ adds $C_2-\gamma+O(x^{-1/3})$
to (19). The integrated zero bound contributes $2/Z+O(Z^{-2})$
as before.

Next suppose that the order $g\ge3$ of $\chi$ is odd. Write
\[
 c_g=\cos(\pi/g),\qquad
 B_g=\prod_p(1-1/p)^{c_g}(1+2c_g/p+1/p^2)^{1/2}.
\]
The local factor is $1+O(p^{-2})$ uniformly in $g$. For odd prime
order, the leading constant $B_g^{-1}$ in the lower bound for the
modulus occurs in \cite[Proposition~1.7]{ref7}. We obtain
\[
 |L(1,\chi)|^{-1}\le B_g\left[e^\gamma
 \bigl(2U-2\log c_g-1+O(U^{-1})\bigr)\right]^{c_g}.
\]
To see this, take the nonnegative weight at the beginning of this
section, so $D_0=-3$, $C_K=2$, and use $x=(\log q/c_g)^2$. For
every prime power, $-\operatorname{Re}\chi(p^j)\le c_g$. On
completing the local logarithms for $p\le x^{1/3}$, the upper
bound for the negative real part is
$\tfrac12\log(1+2c_g/p+1/p^2)$. Relative to $c_g$ times the
absolute prime sum, this adds $\log B_g+O(x^{-1/3})$. The
integrated zero term is now at most $2c_g/Z+O(Z^{-2})$. Thus
the logarithm of the reciprocal is at most
$\log B_g+c_g(\log Z+\gamma-1/Z)+O(Z^{-2})$, as required. In
particular $B_3=1/\sqrt{\zeta(3)}$.

\clearpage
\subsection{A limitation of the absolute-value estimate}

The gain in the additive constant can be compared with a dual
bound. For any real $C^1$ weight $W$ vanishing sufficiently far to
the left, assume $W(u)-1=O(e^{-(1/2+\epsilon)u})$ at $+\infty$
for some $\epsilon>0$. Write $D_0,C_K$ as above and assume
$C_K<\infty$. The quantity relevant to taking absolute values of
the zero and prime sums is
\[
 \kappa(W)=-D_0-2-2\log(C_K/2).
\]
Indeed minimizing $D_0+\log r+C_K/\sqrt r$ for $x=rY^2$ gives
$r=(C_K/2)^2$. The estimate (15) gives $\kappa(W)\ge\kappa$ for
our chosen weight. We show that $\kappa(W)<1.00318$ throughout
the class just specified. This bounds the functional, leaving open
the effect of cancellation in the arithmetic sums.

Use the real function $l$ equal to $1$ on $[0,\infty)$, $-1$ on
$[-0.76,0)$, $0.079$ on $[-1.36,-0.76)$ and zero elsewhere. Write
\[
 A_0=\int_{\mathbb R}(\mathbf 1_{u>0}-l(u))\,du=0.7126,\qquad
 M=\sup_{v\in\mathbb R}\left|\int_{\mathbb R}e^{-u/2}l(u)e^{ivu}\,du\right|.
\]
By analytic continuation $K(-1/2+iv)$ is the Fourier integral of
$e^{u/2}(W(u)-1)$ with phase $e^{-ivu}$, as follows by splitting
the defining integral at $0$ and integrating the constant.
Fourier inversion therefore gives
\[
 D_0\ge-A_0+\int_{\mathbb R}l(u)(W(u)-1)\,du\ge-A_0-MC_K .
\]
In particular $C_K>0$ by Fourier uniqueness. Translating the
weight to $W(u-r)$ changes $D_0$ to $D_0-r$ and $C_K$ to
$e^{r/2}C_K$, preserving $\kappa(W)$. With $r=2\log(2/(MC_K))$
the inequality yields $\kappa(W)\le A_0+2\log M$.

To verify the numerical bound write $d=1.079e^{0.38}<1.6$,
$j=0.079e^{0.68}<0.16$. Direct integration gives
\[
 M^2=\sup_{v\in\mathbb R}
       \frac{|2-de^{-0.76iv}+je^{-1.36iv}|^2}{1/4+v^2}.
\]
The triangle inequality gives a bound below $1.3372$ for $|v|\ge4$.
On $[0,4]$ subtract the numerator from $1.3372(1/4+v^2)$ and
call the result $G(v)$. Expanding the square gives
\[
 |G''|\le2(1.3372)+4d(0.76)^2+4j(1.36)^2+2dj(0.6)^2<8 .
\]
At the $801$ points $n/200$, $0\le n\le800$, the rational
calculation in \texttt{verify\_constants.py} gives a minimum above
$0.0000642$ for the Taylor approximations. For the exponentials
use degree $30$, with error at most $2(0.68)^{31}/31!$, and for
the cosines degree $40$, with error at most $5.44^{42}/42!$.
The combined error is less than $10^{-17}$. The linear interpolation
error is at most $8/(8\cdot200^2)$, so $G>0$. By symmetry and
the tail estimate, $\kappa(W)\le0.7126+\log(1.3372)<1.00318$.
The last comparison uses the degree $10$ lower sum for
$\exp(1.00318-0.7126)$.

\clearpage
\section{A consequence of prescribed quadratic signs}

We record the following consequence of Granville and Soundararajan
\cite[Proposition~9.1]{ref9} in connection with the remark after
\cite[Proposition~6]{ref1}. For a related use of prescribed signs in a dyadic
interval, see Sofos \cite[\S4.4]{sofos}. Let $r_p$ be the least prime quadratic residue
modulo $p$ and let $\log_j$ denote the $j$-fold iterated natural
logarithm. Under GRH, every sufficiently large $(X,2X]$ contains a
prime $p$ with
\[
 r_p\ge\frac{\log p}{2\log 2}
       \bigl(\log_2 p+\log_3 p-1-\log(2\log 2)+o(1)\bigr).
\]
The same conclusion holds for the least quadratic non-residue,
possibly at a different prime.

Indeed, let $p_j$ be the $j$-th prime and set
$k=\lfloor(\tfrac12\log X-3\log_2 X)/\log 2\rfloor$, $y=p_k$.
Prescribe the signs of the Legendre symbols $(p_j/p)$ for $1\le j\le k$.
Use the same signs and cutoff $y$ in \cite[(9.1)]{ref9} at $2X$ and $X$.
The sum of $\log p$ over primes $p\in(X,2X]$ with the prescribed
pattern is
\[
 X2^{-k}+O\bigl(\sqrt X(\log X+\vartheta(y))^2\bigr).
\]
Here $X2^{-k}\ge\sqrt X(\log X)^3$ and
$\vartheta(y)\ll\log X\log_2 X$, so the error is $o(X2^{-k})$.
Take all signs negative to obtain $r_p>y$, or all positive for the
other conclusion. The expansion $p_k=k(\log k+\log_2 k-1+o(1))$
gives all the displayed terms.

More generally, let $k=k(X)\ge1$ satisfy $2^k p_k=o(\sqrt X)$.
Under GRH, uniformly in the prescribed signs $\varepsilon_j\in\{\pm1\}$,
\[
 \#\left\{p\in(X,2X]: p\text{ prime},\
       \left(\frac{p_j}{p}\right)=\varepsilon_j\ (1\le j\le k)\right\}
   =(1+o(1))\frac{X}{2^k\log X}.
\]
Apply the smoothed Chebotarev theorem of Zywina
\cite[Theorem~2.2]{ref20} to the extension of $\mathbb Q$
obtained by adjoining $\sqrt\ell$ for all primes $\ell\le p_k$.
The square classes of the $p_j$ are independent by unique factorization,
so the group has order $2^k$. A prime $p\in(X,2X]$ is unramified for
large $X$, and its Frobenius sends $\sqrt{p_j}$ to
$(p_j/p)\sqrt{p_j}$. Hence each pattern specifies a single Frobenius
class. Only primes up to $p_k$ can ramify, so the logarithm of the
ramification parameter is at most
$(k+1)\log 2+\vartheta(p_k)$. Since the extension is abelian,
each nontrivial irreducible Artin character corresponds to a
nonprincipal Dirichlet character. Thus Artin's holomorphy
conjecture holds here and the Dedekind zeta function factors into
Dirichlet $L$-functions, so the assumed GRH suffices. The
smoothed logarithmically weighted error is therefore
$O_w(\sqrt X\,p_k)=o_w(X2^{-k})$. For each fixed smooth weight $w$
of compact support in $(0,\infty)$ the main term is
$X2^{-k}\int_0^\infty w(u)\,du$. Sandwich the indicator of $(1,2]$
between two such weights. First let $X\to\infty$ and then let their
integrals approach $1$. The resulting logarithmically weighted count
is $(1+o(1))X2^{-k}$, uniformly in the signs.
Since $\log p=\log X+O(1)$ throughout $(X,2X]$, division by $\log X$
gives the stated asymptotic.
The pattern estimate and its application above are consequences
of the cited results. \space
\clearpage
\appendix
\section{A dual certificate at the quadratic parameter}

Here we prove $\mathcal C(1)<1.146521$ independently. A sharper value
is reported in \cite{ref8}. The integer data for this appendix are in
\texttt{dual.json}, and the verifier is \texttt{verify\_dual.py}.

Take a real integrable $q_0(s)$ equal to $e^s$ for $s<0$ and satisfying
$|q_0(s)|\le e^s$ for $s\ge0$. Since $q_0(s)\phi(s)\ge-e^s|\phi(s)|$
on the latter half-line, Fourier inversion and Fubini's theorem give
the CMQR dual inequality
\[
 \mathcal C(1)\le \sup_{y\in\mathbb R}
 \left|2\int_{\mathbb R}q_0(s)e^{-iys}\,ds\right|.
\]
Indeed the inner phase in the pairing with $F(x)$ is $e^{-2ixs}$, so
the supremum runs over $y=2x$.

Use the arrays $K,A$ in the data file. Set $s_j=K_j/10^4$,
$a_j=A_j/10^9$ for $0\le j\le127$, and $a_{-1}=1$. The knots
increase strictly from $s_0=0$ to $s_{127}=2.5$, with $|a_j|\le1$
and $a_{127}=0$. Set $q_0(s)=a_je^s$ for $s_j\le s<s_{j+1}$ and
zero from the last knot onwards. Direct integration gives
\[
 2\int_{\mathbb R} q_0(s)e^{-iys}\,ds=\frac{P(y)}{1-iy},
 \qquad P(y)=\sum_{j=0}^{127}c_je^{-iys_j},\qquad
 c_j=2(a_{j-1}-a_j)e^{s_j}.
\]
The verifier checks $\sum_j|c_j|<153$. We use the looser bound $311$
in what follows. It suffices for $|y|\ge300$ since
$311/\sqrt{1+300^2}<1.146521$. Conjugation reduces the remaining
range to $0\le y\le300$. Put
\[
 U=1.146521,\qquad G(y)=U^2(1+y^2)-|P(y)|^2 .
\]
Expanding the square gives $\|G^{(4)}\|_\infty\le311^2(2.51)^4<4\cdot10^6$,
since the frequencies are differences $s_j-s_k$.

Use steps $1/512,1/128,1/32$ on $[0,10],[10,50],[50,300]$,
respectively. On each of the $18\,240$ intervals $[y,y+h]$ the
cubic Hermite interpolant has Bernstein coefficients
\[
 G(y),\quad G(y)+hG'(y)/3,\quad
 G(y+h)-hG'(y+h)/3,\quad G(y+h).
\]
The interpolation error is at most $4\cdot10^6h^4/384$ by the
Hermite remainder formula. Every computed coefficient exceeds this
quantity by more than $3.4\cdot10^{-6}$.

For the rounding analysis set $S=10^{22}$. Use the Taylor polynomials
of degree $60$ for $e^{s_j}$ and $e^{-ihs_j}$, each with error at most
$21\cdot3^{61}/61!<S^{-2}$. Round each component of the signed
coefficient and of the rotation down to a multiple of $1/S$.
The initial error is at most $2/S$ per term, and the rotation error
is below $3/S$ in complex modulus. The verifier checks at each step
that every computed term has modulus below $60$. Since the exact
rotation has modulus one, a multiplication and subsequent rounding
add at most $(60\cdot3+2)/S<200/S$ to the error.

Even after $50\,000$ steps the error per term is below $2\cdot10^{-15}$.
Thus the errors in $P,P'$ are below $3\cdot10^{-13}$ and $8\cdot10^{-13}$,
respectively. Using $|P|\le311$ and $|P'|\le781$ gives errors below
$10^{-8}$ in $G,G'$ and below $2\cdot10^{-8}$ in the Bernstein
coefficients. All subsequent comparisons are exact. Hence $G>0$
throughout the compact interval. Together with the tail bound this
proves the strict upper bound.

\clearpage
\section{The bilinear remainder at each endpoint}\label{app:bilinear}

We derive the estimate used in Section~4.1 directly from
\cite[Theorem~4, (3.1)]{ref11}. Fix $t>0$, set $x=tX$ and recall that
$q=X^{\theta+o(1)}$, $1/2\le\theta<2/3$ and
$0<\delta<1/2-3\theta/4$. For $M=X^{1-\delta}/q$ and
$N=X^{1/2-\delta}/q^{3/4}$ we claim that
\[
 S_t=\sum_{\substack{m\le M,\ n\le N\\(mn,q)=1}}
      a_m b_n R_t(mn)
 \ll_{\delta,t} \frac{X^{1-\delta/5}}q
 \qquad (|a_m|,|b_n|\le1).
\]
The estimate is uniform in the reduced class $a\bmod q$.

For $(d,q)=1$ the two congruences defining $R_t(d)$ select a single
class modulo $dq$, so $|R_t(d)|\le1$. The terms with $m=1$ or $n=1$
therefore cost $O(M+N)=O(X^{1-\delta}/q)$. Divide the rest into
blocks $R<m\le2R$, $T<n\le2T$ with $R,T$ powers of two, setting
coefficients beyond the cutoffs equal to zero. Write $R=X^\mu$ and
$T=X^\nu$, so
\[
 \mu\le1-\theta-\delta+o(1),\qquad
 \nu\le\tfrac12-\tfrac34\theta-\delta+o(1).
\]
For $\mu\le\theta/2+\delta$ the block sum $S_{R,T}$ has modulus at most
$RT\le X^{1/2-\theta/4+o(1)}$. Since $1/2-\theta/4<1-\theta-\delta$,
these blocks give the required saving.

Suppose now that $\mu>\theta/2+\delta$. Cauchy's inequality in $m$
and the cited mean-square estimate, with loss $x^{\delta/100}$, give
\[
 |S_{R,T}|^2
 \le R\sum_{\substack{R<m\le2R\\(m,q)=1}}
     \left|\sum_{\substack{T<n\le2T\\(n,q)=1}} b_n R_t(mn)\right|^2
 \ll_{\delta,t} RT X^{\delta/100}\sum_{i=1}^7 D_i ,
\]
since $\sum_{T<n\le2T}|b_n|^2\le T$. The table lists the seven terms
and lower bounds for $\Delta_i=2-2\theta-\log_X(RT D_i)$, up to $o(1)$.

\begin{center}
\begingroup
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{0.94\linewidth}{@{\extracolsep{\fill}}clll@{}}
\toprule
$i$ & $D_i$ & $\Delta_i+o(1)$ & Lower bound \\
\midrule
1 & $x/(qT)$ & $1-\theta-\mu$ & $\delta$\\
2 & $x/q^{3/2}$ & $1-\theta/2-\mu-\nu$ & $5\theta/4-1/2+2\delta$\\
3 & $q^{1/2}T$ & $2-5\theta/2-\mu-2\nu$ & $3\delta$\\
4 & $x/(q^{3/4}R^{1/2})$ & $1-5\theta/4-\mu/2-\nu$ & $3\delta/2$\\
5 & $x^{3/2}/(q^{5/4}RT^{1/2})$ & $1/2-3\theta/4-\nu/2$ & $1/4-3\theta/8+\delta/2$\\
6 & $x^{3/2}/(q^2R^{1/2}T^{1/2})$ & $1/2-(\mu+\nu)/2$ & $7\theta/8-1/4+\delta$\\
7 & $x^2/(q^{7/4}R^{3/2}T)$ & $\mu/2-\theta/4$ & $\delta/2$\\
\bottomrule
\end{tabular*}
\endgroup
\end{center}

The first six bounds use the upper limits on $\mu,\nu$. The last uses
the lower limit on $\mu$, which explains the preceding split.
Every entry in the last column is at least $\delta/2$. Taking square
roots gives $|S_{R,T}|\ll_{\delta,t} X^{1-\theta-49\delta/200+o(1)}$.
There are $O(\log^2 X)$ blocks. As $49/200>1/5$, summation proves the
claim. Applying it at $v$ and $u$ bounds $S_v-S_u$ as required.
\clearpage
{\normalsize
\interlinepenalty=10000

}













\ifprintcertificates
\clearpage
\pdfbookmark[0]{Numerical data and verification programs}{verification}
\begingroup
\fancyhead[L]{\small\color{navy}Numerical data and verification programs}
\newcommand{\certificatefile}[2]{%
  \clearpage
  \pdfbookmark[1]{#2}{listing.\detokenize{#1}}%
  \fancyhead[R]{\small\ttfamily\color{navy}\detokenize{#1}}%
  \section*{#2}
  \VerbatimInput[fontsize=\footnotesize,breaklines=true,
    breakanywhere=true,breakautoindent=false,breakindent=1em,
    breaksymbolleft={},numbers=left,numbersep=7pt,
    firstnumber=1]{#1}%
}

\certificatefile{knots.json}{Spline numerators for Section 5}

\certificatefile{dual.json}{Dual certificate for Appendix A}

\certificatefile{verify_all.py}{Running the checks}

\certificatefile{verify_splines.py}{Bernstein integration}

\certificatefile{crosscheck.py}{Independent antiderivative calculation}

\certificatefile{verify_constants.py}{Elementary inequalities and constants}

\certificatefile{verify_dual.py}{Hermite bounds for the dual certificate}

\certificatefile{recheck_numeric.py}{Independent numerical checks}

\certificatefile{audit_splines.py}{Verification by chord interpolation}

\certificatefile{verification.txt}{Reference output}

\clearpage
\endgroup
\fi
\end{document}